\documentclass[11pt]{article}
\usepackage{mulikas-article}
\RequirePackage{amsthm}
\newtheoremstyle{ega}
  {\topsep}
  {\topsep}
  {\normalfont\itshape}
  {0pt}
  {\normalfont\bfseries}
  {.}
  {0.5em}
  {\thmname{#1~}\thmnumber{#2}\thmnote{\textmd{~({\itshape#3})}}}
\theoremstyle{ega}
\newtheorem{theorem}[theorem]{Theorem}
\newtheorem{proposition}[proposition]{Proposition}
\newtheorem{lemma}[lemma]{Lemma}
\ifdefined\pdfmapfile
  \IfFileExists{pdftex.map}{}{\pdfmapfile{=lm.map}\pdfmapfile{+symbols.map}\pdfmapfile{+cm.map}\pdfmapfile{+cmextra.map}}
\fi
\hypersetup{pdftitle={Anti-Ramsey Numbers of Linear Forests with Odd-Order Paths},
 pdfauthor={Duo-Lei Wang},pdfsubject={AI-assisted working draft; author personal proof review pending},
 bookmarksnumbered=true,bookmarksdepth=2,linktoc=all}
\newcommand{\ar}{\operatorname{AR}}
\newcommand{\cb}[1]{\binom{#1}{2}}

\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title{\vspace*{-2.8em}Anti-Ramsey Numbers of Linear Forests with Odd-Order Paths}
\author{Duo-Lei Wang\\[.35em]
 {\small School of Science and Engineering}\\
 {\small The Chinese University of Hong Kong, Shenzhen}\\
 {\small Shenzhen 518172, China}\\[.2em]
 {\small\href{mailto:duoleiwang@link.cuhk.edu.cn}{\texttt{duoleiwang@link.cuhk.edu.cn}}}}
\date{\textbf{AI-assisted working draft}\quad\small December 2026}
\begin{document}
\maketitle
\vspace{-1.1em}
\begin{abstract}
Let $F$ consist of $q\ge2$ vertex-disjoint paths of odd order at
least three. Write $N=|V(F)|$ and $b=(N-q)/2-1$. We show that
the maximum number of colors on $K_n$ avoiding a rainbow $F$ is
\[
  1+\max\left\{\binom{N-2}{2},\ bn-\binom{b+1}{2}\right\}
  \qquad(n\ge N).
\]
The linear expression was known for sufficiently large $n$.
To determine the exact transition we use a longest cycle in a graph
with one edge of each color, then assign distinct vertices to gaps
between prescribed positions on the paths. A separate reduction removes
three-vertex components. We use the earlier all-host result for a
union of three-vertex paths.
\end{abstract}

\begingroup\small\noindent\textbf{AI-assisted working draft.}
AI tools substantially generated the mathematical proof development, Lean
formalization and writing, under the author's direction. Some parts have
been checked and understood by the author, but the full manuscript has not
yet undergone personal proof review. This version is made available on the
basis of the author's confidence in the separate Lean~4 verification.
A reviewed manuscript will be released after the author's personal review.
\url{https://github.com/linmuidanya/odd-forest-lean}\par\endgroup
\vspace{-1em}
\begingroup\small\linespread{.85}\selectfont\setlength{\parskip}{0pt}\tableofcontents\endgroup
\clearpage
\section{The formula and the reduction}\label{sec:main}
A subgraph of an edge-colored complete graph is \emph{rainbow} if its edges
have pairwise distinct colors. Write $\ar(n,F)$ for the maximum number of
colors on $K_n$ without a rainbow copy of $F$. Thus the forcing threshold
is $\ar(n,F)+1$. A path $P_j$ has $j$ vertices. All unions of target
paths are vertex-disjoint.

Fix $q\ge2$ and write
\[
 F=\bigsqcup_{i=1}^{q}P_{2a_i+1},\quad a_i\ge1,\qquad
 h=\sum_i a_i,\quad b=h-1,\quad N=2b+q+2,\quad k=N-2 .
\]
Set $B_j(n)=jn-\binom{j+1}{2}$, the number of edges incident with at least
one member of a fixed $j$-set.

\begin{theorem}\label{thm:main}
For integers $q\ge2$, $a_1,\ldots,a_q\ge1$ and $n\ge N$,
\begin{equation}\label{eq:main}
 \boxed{\quad \ar(n,F)=1+\max\left\{\cb k,B_b(n)\right\}.\quad}
\end{equation}
\end{theorem}
We use $S_F(n)=2+\max\{\cb k,B_b(n)\}$ and write $S(n)$ when the target is clear.

\subsection{Earlier results and the change of branch}
For fixed $F$, Fang, Gy\H ori, Lu and Xiao \cite[Corollary~1]{FGLX}
proved the value $B_b(n)+1$ for sufficiently large $n$. Their parameter
$s$ is $h-2$ in our notation. The finite-host problem includes determining
where that expression applies. For $qP_3$, Gilboa and Roditty
\cite[Corollary~4.3 and the following remark]{GR} give the forcing
threshold $B_{q-1}(n)+2$ for $n>5q+1$ and conjecture the exact
maximum of the two expressions in their forcing convention.
The two terms agree at $n=5q-3$. For this family the all-host result
\cite[Proposition~3.1]{Short} gives
\[
 \ar(n,qP_3)=1+\max\{\cb{3q-2},B_{q-1}(n)\}\qquad(n\ge3q).
\]
This is precisely \eqref{eq:main} for that family.

The lower bound follows from the constructions of
\cite[Proposition~1]{FGLX}. Give the edges of a $k$-clique private
colors and all other edges one more
color. A copy must meet at least two vertices off the clique. If only one
edge of the copy met these vertices it would be an isolated edge component.
For the second construction give all edges meeting a fixed $b$-set private
colors and all remaining edges one more color. At most $2b$ of the $2h$
target edges meet the set. These constructions prove the lower bound.

The two terms in the maximum agree at the real order
\begin{equation}\label{eq:star}
 n_*=\frac{5b}{2}+2q-\frac12+\frac{q(q-1)}{2b}.
\end{equation}
Write $s=n-N$, $\beta=b[n_*-n]_+$ and $\xi=b[n-n_*]_+$, where
$[x]_+=\max\{x,0\}$. Then $S(n)=B_b(n)+2+\beta=\binom k2+2+\xi$.
In particular the first host with larger linear term is $\lfloor n_*\rfloor+1$.
A tie, when integral, belongs to both expressions.
For instance the values for $P_3\sqcup P_5$ at $n=8,9,10$ are
$16,16,18$. Those for $3P_3$ at $n=11,12,13$ are $22,22,24$.

\subsection{Order of proof}
We may assume henceforth that at least one order exceeds three, so that
$b\ge q$. Section~\ref{sec:cycles} restricts the longest cycle in a
rainbow representative and estimates the edges missing on that cycle.
The rest of the proof has two inductions, each over all admissible hosts.
\begin{enumerate}
\item First suppose all paths have order at least five.
Section~\ref{sec:base} treats two to four paths. For at least five,
Sections~\ref{sec:long}--\ref{sec:rows} use the cycle to locate a
set of vertices for the alternating positions of the paths.
Sections~\ref{sec:assignment}--\ref{sec:five} fill the remaining
positions by Hall's theorem. The only smaller forest used in these
sections is obtained by deleting a $P_5$, when one is present and
$q\ge6$.
\item Section~\ref{sec:delete} removes a prescribed $P_3$ while
retaining every longer path. If only one longer path is present,
the induction stops with that path and one triple, a case already
settled by \cref{lem:range,lem:wedge}. The all-triple family enters
separately through \cite[Proposition~3.1]{Short}.
\end{enumerate}
\section{A longest cycle in a representative}\label{sec:cycles}
Suppose an avoiding coloring uses at least $S(n)$ colors. Merge colors
until exactly $S(n)$ remain. Any rainbow subgraph after merging is also
rainbow before merging. Choose a spanning graph $R$ with one edge of
each color, minimizing its number of connected components. The color of
each host edge joining different components is represented by a bridge
of $R$. Otherwise exchanging that representative for the joining edge
reduces the number of components.

A rainbow $P_N$ suffices, by dividing its vertex sequence at the prescribed
orders. In particular, two disjoint cycles of $R$ give a rainbow path
covering both cycles. In one component use a shortest connecting path.
In different components use an edge of the host, whose representative
bridge lies on neither cycle. Open the cycles at the joining vertices.

Let $C$ be a longest cycle of $R$ and put
\[
 c=|C|,\quad \ell=k-c,\quad t=q-\ell=c-2b,\quad Y=V(R)\setminus V(C),\quad
 w=n-c,\quad w_*=n_*-c.
\]
We identify a cycle with its vertex set in degree and edge counts. Write
\[
 T=e_R(C,Y),\qquad e=e_R(Y),\qquad D=\cb c-e_R(C).
\]
The exact count is
\begin{equation}\label{eq:surplus}
 T+e-D=\ell c+\cb{\ell}+2+\xi.
\end{equation}
When an upper bound for $T+e-D$ is affine in $w$ of slope between $0$
and $b$, it suffices to compare it at $w_*$ with the right side at
$\xi=0$. This follows from $\xi=b[w-w_*]_+$. We will also use this
observation for a maximum of such affine bounds.

\subsection{The range of the circumference}
\begin{lemma}\label{lem:range}
A longest cycle exists, and $2b+2\le c\le k$.
\end{lemma}
\begin{proof}
We use the Erd\H os--Gallai circumference bound \cite{EG} and Kopylov's
two-connected bound \cite{Kop}, in the forms of
\cite[Theorems~1.1 and 1.3]{Luo}. The first gives
$c\ge 2S(n)/(n-1)>8b/5$. The slopes of $2S(n)-\tfrac85 b(n-1)$ are
$-8b/5$ and $2b/5$, so its minimum is
\[
 2S(n_*)-\tfrac85 b(n_*-1)
 =\tfrac45 bq+\tfrac25 b+\tfrac15 q(q-1)+4>0.
\]
In particular $R$ has more than $n-1$ edges. If $c\ge N$, cut the cycle.
If $c=N-1$, open it at an edge to the exterior, using the bridge
observation if necessary. This proves $c\le k$.

Suppose $c\le 2b+1$ and let $B$ be the maximal two-connected block
containing $C$, of order $v$. A component outside $B$ attaches at most
at one vertex of $B$. A cycle in the component together with its
attachment has order at most $\ell+2$. Indeed, if it meets $C$ at the
attachment, the two cycles yield a path on their combined orders
minus one vertex. If they are disjoint, use the connecting path above.
The same estimate applies in a separate component. Erd\H os--Gallai
therefore charges at most $u=(\ell+2)/2$ edges per added vertex.
Here $u\le b$ since $\ell<q+2b/5$ and $b\ge q$ (for $b=2,3$ use integrality).

For $v>c$, put $z=\lfloor c/2\rfloor$. Kopylov's bound with forbidden
cycle order $c+1\ge5$ gives
\[
 e_R(B)\le\max\left\{
 \cb{c-1}+2(v-c+1),\
 \cb{c+1-z}+z(v-c-1+z)\right\}.
\]
The second expression is at most $B_z(v)+1\le B_b(v)+1$.
Adding the branches would give at most $B_b(n)+1$ edges, a contradiction.
For the first expression use $\binom c2+2(v-c)$, also valid for $v=c$.

If $\ell\ge2$, then $2\le u$ and the required positive margin is
\begin{equation}\label{eq:block}
 2+\ell\left(k-\frac{\ell+1}{2}\right)
       -\frac{\ell+2}{2}\left(\frac b2+\frac{3q}{2}-1+\ell\right)>0,
\end{equation}
where we used $w_*\le b/2+3q/2-1+\ell$. The left side is concave
in $\ell$. For $q=3+x$ and $b=q+y$, its values at $q-1$ and
$q+2b/5$ are
\[
 3+3x+3y+x^2+\tfrac74xy,\qquad
 \tfrac9{25}+\tfrac{41}{25}x+\tfrac{549}{100}y
 +\tfrac{21}{25}x^2+\tfrac{213}{100}xy+\tfrac{27}{50}y^2.
\]
For $q=2$, four times the left side is $(7b-2)\ell-4\ell^2-2b$.
At $2$ this is $12b-20$, and at $2+2b/5$ it is
$(54b^2+120b-500)/25>0$ for $b\ge3$. If $b=2$, only $\ell=2$ occurs here.

Finally $\ell=1$ in this argument requires $q=2$ and $c=2b+1$.
If $v=c$, the margin with slope $3/2$ is
$5b/4-3/4-3/(2b)>0$. For $v>c$, retain the exact first
Kopylov expression. The saving $c-3$ gives margin $3b-4-2/b>0$
with slope two. This proves the lemma.
\end{proof}

\subsection{Spokes, spacing and equal-order exchanges}
An edge joining an exterior vertex to $C$ is a \emph{spoke}.
A vertex of $Y$ incident with a spoke is \emph{active}. Write
$d_C(y)=|N_R(y)\cap C|$ and $p=\max_{y\in Y}d_C(y)$.
Choose $C$ among longest cycles to maximize $p$.

\begin{lemma}\label{lem:space}
Every cycle in $Y$ has order at most $\ell+1$. A path in $Y$ beginning
at an active vertex has order at most $\ell+1$. Let $y,z$ be distinct
ends of a path of order $r$ in $Y$. Distinct cycle contacts of $y$ and $z$
have cyclic distance at least $r+1$. In particular
\[
 \begin{array}{ll}
 2d_C(y)+d_C(z)\le c,\quad d_C(y)+d_C(z)\le 2c/3,
       & yz\in E(R),\\
 d_C(y)+d_C(z)\le c/2,& \text{$y,z$ have a common neighbor in $Y$.}
 \end{array}
\]
\end{lemma}
\begin{proof}
The first two assertions follow by joining cycles or opening $C$ at a
spoke. The distance follows by replacing a shorter arc with the exterior
path and its two spokes. For an individual vertex the contacts are
nonconsecutive, by longestness. To verify the first degree bound, let
$A_y,A_z$ be the two contact sets. Each successor of $A_y$ misses $A_z$,
as does each member of $A_y\setminus A_z$. For a common contact its
second successor also misses both sets, by the distance bound in both
directions. These are $2|A_y|$ different vertices outside $A_z$.
Interchanging $y,z$ and adding gives the second bound. For a common
exterior neighbor, the gaps in $A_y\cup A_z$ are at least two and
each gap starting at a common contact is at least four. Summing gives
the conclusion, which is immediate for at most one contact.
\end{proof}

\begin{lemma}\label{lem:loss}
Suppose $p\ge2$. Orient $C$, let $A$ be the contacts of a vertex
$x\in Y$ attaining $p$, and set
\[
 I=A^+,\quad J=A^-,\quad W=c-2p,\quad d=|I\setminus J|,
 \qquad L_p=p(c-p-1)/2.
\]
Superscripts $+$ and $-$ denote successors and predecessors.
Then $p\le c/2$, and a row $y\in Y\setminus\{x\}$ meeting $I\cup J$
has $d_C(y)\le W+1$. Moreover $D\ge L_p$ and
\begin{equation}\label{eq:gain}
 D-L_p\ge
 \begin{cases}
 (p-2)W/2,&d=1,\\[2pt]
 \max\{(p-d)W/2,\ d(p-1)/2\},&d\ge2 .
 \end{cases}
\end{equation}
For $d\ge2$ one can add
$\frac12\sum_{v\in C\setminus(I\cup J)}(c-1-d_C(v))$
to the second entry of the maximum.
\end{lemma}
\begin{proof}
No two contacts of $x$ are consecutive. Suppose $y$ sees $a^+$ for
$a\in A$. For $u\in A\setminus\{a\}$, a contact at $u^+$ would give
a cycle on $c+2$ vertices. Use $a,x,u$, run backwards to $a^+$, go
through $y$ to $u^+$ and follow $C$ to $a$. A contact at $u^{++}$
gives the same splice omitting $u^+$, unless $u^{++}=a$, which is
excluded by nonconsecutiveness at $y$. The position $a^{++}$ is also
excluded. The $2p-1$ forbidden positions are distinct. Reverse the
orientation for $J$.

Any two positions of $I$ are ends of a Hamilton path on $C\cup\{x\}$,
obtained by using $x$ between their predecessors and reversing one arc.
They are nonadjacent and their degrees into $C$ sum to at most $c$.
Indeed an edge between the ends closes the path. If their degree sum
were at least $c+1$, some consecutive pair along the path would allow
one to close it after reversing a terminal segment. Neither end sees $x$.
This proves the assertion and its reverse for $J$. In particular
$\sum_{i\in I}d_C(i)\le pc/2$. Bounding the rest of $C$ by a clique
gives $D\ge L_p$.

There are $p-d$ members of $I\cap J$, one in each gap of two edges
between successive members of $A$. Replacing such a member by $x$
preserves the order of the cycle. The displaced vertex has its old
cycle degree into the new cycle, since it does not see $x$.
Maximality of $p$ bounds this degree by $p$.
If $d\ge2$ the other $d$ vertices of $I$ average at most $c/2$.
This saves $(p-d)W/2$ in the preceding estimate. For $d=1$ the
remaining vertex has degree at most $c-p$ since $I$ is independent,
giving the first line
of \eqref{eq:gain}. Finally, for $d\ge2$, sum the missing degrees
over $I\cap J$, $I\setminus J$ and $J\setminus I$. They contribute at least
\[
 (p-d)(c-1-p)+2d(c/2-1)=2L_p+d(p-1).
\]
The missing degrees on the complement give the stated additional term.
\end{proof}

\subsection{The cycle of order \texorpdfstring{$N-2$}{N-2}}
\begin{lemma}\label{lem:wedge}
If $\ell=0$, then active vertices are isolated in $R[Y]$, the cycle
positions receiving spokes form an independent set on the cycle,
and $p\ge2$. In this case $F$ cannot have a three-vertex component.
\end{lemma}
\begin{proof}
An active vertex incident with an exterior edge gives a path of order
$c+2=N$ by opening $C$. Two consecutive positions receiving spokes
give the same path with a leaf at each end, or a longer cycle if their
exterior neighbor is the same. The exterior is a forest by
\cref{lem:space}.

If $p\le1$ then $T+e\le w$. At least two colors occur on host edges
off $C$, since $S(n)\ge\binom c2+2$. Some wedge $u,y,z$, with
$u\in C$ and $y,z\in Y$, is rainbow. Otherwise every exterior pair
and all spokes from its two endpoints have the same color, so all
edges off $C$ share a color. Exclude the two wedge colors from $R[C]$.
At most $D+2\le w-\xi\le w_*\le c-3$ pairs are missing. Every
nonadjacent pair now has degree sum at least $c$, since the missing
edge between its ends is counted twice. Ore's criterion \cite{Ore} gives a
Hamilton cycle. Open it at $u$ and append the wedge.

If $F$ has a $P_3$, then $R[Y]$ is a matching and each cycle position
receives at most one spoke. Otherwise take the triple in $Y$, or center
it at the position receiving two spokes, and use the necessary $c-1$
consecutive cycle vertices for the other components. Hence
$T\le c/2$ and $e\le w/2$. For $p\ge2$ the concave function $L_p$ on
$[2,c/2]$ is at least $c-3$ since $c\ge6$. At $w_*\le c-3$ this gives
$T+e-D\le3/2$, contradicting \eqref{eq:surplus}.
\end{proof}

\section{Two to four paths of order at least five}\label{sec:base}
\begin{proposition}\label{prop:small}
If $2\le q\le4$ and $a_i\ge2$ for all $i$, then
\eqref{eq:main} holds for every $n\ge N$.
\end{proposition}
We prove the proposition throughout this section. We have $b\ge2q-1$.
Use the setup of \cref{sec:cycles}, and put $Q=q(q-1)/(2b)$, so
$w_*=b/2+q-1/2+Q+\ell$.

\subsection{The longest possible cycle}
Assume $\ell=0$. By \cref{lem:wedge}, $p\ge2$. Write $z$ for the number
of positions receiving spokes and $u$ for the number receiving at least
two. If $u=0$ then $T+e\le c/2+w-1$, which is too small by
$D\ge c-3$ and $w_*<c/2$. Suppose $u>0$. With $L$ the shortest
prescribed order, put $a=(L-3)/2$. A position receiving at least two
spokes excludes every spoke at distance $2a$ in either direction.
Otherwise choose distinct exterior neighbors and use them as ends
of $P_L$, taking $L-2$ consecutive cycle vertices between them. The
rest of the cycle supplies the other paths.

The $z$ positions are separated by at least two cycle edges. If all gaps
are two, the exclusion just proved is impossible. Otherwise partition
the positions into maximal runs of gaps two. There are at most $c-2z$
runs. A run of $r>a$ positions can have at most $\max\{0,2a-r\}$
positions receiving at least two spokes, since a position with another
$a$ steps away in the run is excluded. Thus
\begin{equation}\label{eq:runs}
 u\le a(c-2z),\qquad a\le (b-q+1)/q.
\end{equation}
If $z=p$ there are exactly $d$ runs. The active rows are isolated
and the remaining rows induce a forest. Counting the spokes first
by rows and then by positions gives
\begin{equation}\label{eq:twoways}
 T+e\le\min\{pw,\ u(w-1)+z\}.
\end{equation}

Here are the comparisons with \eqref{eq:surplus}. Write $G=D-L_p$
and
\[
 R_p=pw_*-L_p=p\left(\frac{q-b+p}{2}+Q\right).
\]
When $p\le b$ the first bound in \eqref{eq:twoways} suffices if
$R_p-G<2$. In particular $R_2=q-b+2+2Q<2$.

\step{The range $3\le p\le b-2$}
Here $W\ge q+4$. Equation \eqref{eq:gain} gives
$G\ge3(p-1)/2$, by using its first estimate for $d\le2$ and its
second term for $d\ge3$. We have $R_p<3p/2$ except possibly for
$q=4,\ p=b-2$. In that case $W=8$ and $p\ge5$.
For $d\le3$ use $G\ge4(p-3)$, and for $d\ge4$ use
$G\ge2(p-1)$. Both give $G\ge2(p-1)$, whereas $R_p<2p$.

\step{The range $p=b-1$ with $p\ge3$}
We have $W=q+2$ and $G\ge p-1$. This suffices for $q=2$.
If $d\ge q+1$, then $G\ge(q+1)(p-1)/2$, and
$G+2-R_p\ge p(1-Q)+(3-q)/2>0$.
Otherwise $u\le aq\le p-q+2$. Indeed use $d\le q$ if $z=p$,
and $c-2z\le q$ if $z>p$. The second estimate in
\eqref{eq:twoways}, with $z\le p+\lfloor(q+2)/2\rfloor$,
reduces the bound for $R_p-G$ by at least
\[
 (q-2)(w_*-1)-\lfloor(q+2)/2\rfloor .
\]
The resulting upper bounds are $9/2-b/2-6/b$ for $q=3$ and
$9/2-b/2-18/b$ for $q=4$. Both are less than two.

\step{The range $p\ge b$}
The second estimate in \eqref{eq:twoways} has slope at most
$aW\le b-q+1$. At $w_*$ its upper bound
$a(c-2z)(w_*-1)+z$ decreases with $z$, so use $z=p$.
For $p=b$, after subtraction of $L_b$ this gives at most
\[
 b/2+(q-1)(3/2-q/2-Q).
\]
Subtracting $G\ge b-2$ gives less than two. For $p>b$ the
upper bound has already decreased by at least $2w_*-3$, and
$L_p$ is nondecreasing at the integer points up to $\lfloor c/2\rfloor$.
This completes the case $\ell=0$, including the entire two-path case.

\subsection{Exterior edges for the shorter cycles}
By \cref{lem:range}, the remaining possibilities are
\[
 (q,\ell)=(3,1),\ (4,1),\ (4,2).
\]
Put $K_\ell=\ell c+\binom{\ell}{2}+2$.
For $\ell=1$ the exterior is a forest. Every component containing an
active row is a star centered at that row, by \cref{lem:space}. An edge
with two active ends is a component by itself.

For $\ell=2$, put $U=\{y\in Y:d_C(y)>c/4\}$ and $V=Y\setminus U$.
Every row has at most one neighbor in $U$, by the common-neighbor
bound of \cref{lem:space}. If a component of $R[V]$ meets the
neighborhood of $x\in U$, it is a star centered at a neighbor of $x$.
In fact a path of order three in that component starting at this
neighbor would give a path of order four starting at $x$.
Every other component of $R[V]$ of order $v$ has at most
$3(v-1)/2$ edges, by its circumference.

We obtain the estimates
\begin{equation}\label{eq:exterior}
 T+e\le
 \begin{cases}
 (\max\{1,p\}+\ell-\tfrac12)w-\tfrac32(\ell-1),&p\le c/3,\\
 pw,&p>c/3.
 \end{cases}
\end{equation}
For the first line when $\ell=1$, each inactive row pays for at most
one edge in the forest, and active pairs form a matching. When $\ell=2$
use $e\le3(w-1)/2$. For the second, charge each exterior
edge against the deficits $p-d_C(y)$. An active pair when $\ell=1$,
or a matching edge of $R[U]$ when $\ell=2$, has a combined deficit of
at least one since $2p>\lfloor2c/3\rfloor$. In the first case all other
edges are paid for by inactive vertices. In the second case each member
of $V$ has deficit at least two, since $c\ge16$ and
$\lfloor c/3\rfloor+1\ge\lfloor c/4\rfloor+2$. A star component of $V$
of order $v$ has at most $v$ edges to $U$ and $v-1$ internal edges.
The remaining components have already been bounded.

\subsection{The range below \texorpdfstring{$b$}{b} contacts}
For $3\le p\le c/3$ we have $W\ge p$. Equation \eqref{eq:gain}
therefore gives $G\ge p(p-1)/4$. For $d\ge2$ use the larger of
$(p-d)W/2$ and $d(p-1)/2$, and for $d=1$ use $p\ge3$.
To make the end comparisons explicit define
\[
 f(p)=K_\ell+L_p-(p+\ell-\tfrac12)w_*+\tfrac32(\ell-1).
\]
We need $f(1)-L_1>0$ for $p\le1$, $f(2)>0$, and
$f(p)+p(p-1)/4>0$ on $[3,c/3]$. The last function is concave.
Here are the four expressions in that order, each multiplied by $72b$
and expanded in $x=b-2q+1$. The last column is at $p=c/3$.
\begin{center}
\begingroup\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}cclll@{}}
\toprule
$(q,\ell)$&$p\le1$&$p=2$&$p=3$&$p=c/3$\\
\midrule
$(3,1)$&$1476+810x+90x^2$&$2340+1566x+198x^2$&$1584+1638x+234x^2$&$468+834x+218x^2+16x^3$\\
$(4,1)$&$2880+1134x+90x^2$&$5472+2322x+198x^2$&$4536+2502x+234x^2$&$136+1386x+294x^2+16x^3$\\
$(4,2)$&$5976+2394x+198x^2$&$7560+3438x+306x^2$&$5868+3510x+342x^2$&$352+1682x+326x^2+16x^3$\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
For $c/3<p\le b-1$, $W\ge4$ gives $G\ge p-1$.
The function $pw_*-L_p-(p-1)$ increases in this interval.
At $p=b-1$ the three values of $2b(K_\ell+L_p+p-1-pw_*)$
are $46+13x+x^2$, $12$ and $110+21x+x^2$, respectively.
This excludes $p<b$.

\subsection{Spoke assignments on alternating positions}\label{sec:patterns}
Write the component orders in a chosen order as $L_1,\ldots,L_q$.
Measure offsets around the cycle starting at zero. When $\ell=1$,
shorten the first component by two vertices and the second by one.
Put the resulting blocks consecutively around the cycle, followed by the
unchanged blocks. Restoring the missing vertices by exterior leaves
requires distinct neighbors at the positions
\begin{equation}\label{eq:three}
 0,\quad L_1-3,\quad L_1+L_2-4.
\end{equation}
When $\ell=2$, shorten the first and third components by two each. The
required positions are
\begin{equation}\label{eq:four}
 0,\quad L_1-3,\quad L_1+L_2-2,\quad L_1+L_2+L_3-5 .
\end{equation}
All offsets are even. Every translate of the indicated positions must
fail to have distinct exterior neighbors.

We first exclude $p=b+1$, the maximum possible value. Consider a
translate with $r=\ell+2$ positions all belonging to $A$, and $g$ active
rows confined to $A$, including the witness $x$. The number of
incidences from the translate to these rows is at most
\begin{equation}\label{eq:failure}
 \max\{(r-2)g+2,\ r(r-1)\}.
\end{equation}
Indeed, by Hall's theorem \cite{Hall} some $j$ positions have at most $j-1$
neighbors in these rows. The witness gives $j\ge2$. The convex
bound $(r-j)g+j(j-1)$ has its maximum at $j=2$ or $j=r$.

If $c$ is even, $A$ is a full alternating side, $W=0$, and every
active row with a contact off $A$ has degree at most one by \cref{lem:loss}. Sum
\eqref{eq:failure} over the $p$ translates, counting each position
$r$ times. For $r=3$ this gives $T\le p(g+2)/3+w-g$ if $g\ge4$,
and $T\le2p+w-1$ otherwise. For $r=4$ it gives
$T\le p(g+1)/2+w-g$ if $g\ge5$, and $T\le3p+w-1$ otherwise.

For odd $c$ we have $q=4,\ell=1$ and $A$ is an arc of $p$ alternating
positions with one gap of three edges at its ends. Use the two shortest
orders in \eqref{eq:three}. The span in steps of two is
$(L_1+L_2-4)/2\le(b-1)/2$, since $L_1+L_2\le N/2=b+3$.
At least $(b+3)/2$ translates fit on the arc. When $g\ge4$ each
loses $2g-2$ incidences by \eqref{eq:failure}, and a missing incidence
is counted at most three times. Other active rows have degree at most
two, by \cref{lem:loss} and $C\setminus A=I\cup J$. Charge one half
per active row for active pairs and one per inactive row for remaining
exterior edges. Thus for $g\ge4$,
\[
 T+e\le(p+\tfrac12)g-\frac{(b+3)(g-1)}3
                  +\frac52(w-g).
\]
This is increasing in $g$. For $g\le3$ omit the subtraction and use
$g\le3$.

Combining these estimates with $e\le(\ell+1)(w-1)/2$ in the even
case gives the following two bounds in each row, one of which applies.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
$(q,\ell)$ & More confined rows & Fewer confined rows\\
\midrule
$(3,1)$ & $p(w+2)/3+w-1$ & $2p+2(w-1)$\\
$(4,1)$ & $(2b/3+1/2)w+(b+3)/3$ & $3(p-2)+5w/2$\\
$(4,2)$ & $p(w+1)/2+3(w-1)/2$ & $3p+5(w-1)/2$\\
\bottomrule
\end{tabular}
\end{center}
Each slope is at most $b$. Subtracting the entries at $w_*$ from
$K_\ell+L_p$ and multiplying by $12b$ gives, in order,
\[
\begin{array}{ll}
372+284x+60x^2+4x^3,&348+354x+84x^2+6x^3,\\
160+175x+35x^2+2x^3,&912+639x+111x^2+6x^3,\\
528+411x+66x^2+3x^3,&1416+837x+129x^2+6x^3 .
\end{array}
\]
This contradicts \eqref{eq:surplus} in each case.

\subsection{Exactly \texorpdfstring{$b$}{b} contacts}
Now $p=b$, $W=t$ and $1\le d\le t$. Set $\tau=bw-T-e\ge0$.
Equations \eqref{eq:surplus} and \eqref{eq:star} give
\begin{equation}\label{eq:tau}
 G+\tau+\beta=bw_*-K_\ell-L_b=
 \begin{cases}
 b-1,&t=2,\\
 3b/2+1,&t=3 .
 \end{cases}
\end{equation}
Call an exterior row full if its cycle degree is $b$.

\step{The case $t=2$}
If $d=2$, the missing-degree sum in \cref{lem:loss} gives
$G\ge b-1$, so equality holds. All pairs incident with $A$ inside
the cycle are present, since $I\cup J=C\setminus A$.
Also $\tau=0$. For $\ell=1$ an active pair costs at least
$2b-1-\lfloor2c/3\rfloor\ge1$ in $\tau$, and an inactive row
costs at least $b-1$. For $\ell=2$, in the notation of the proof
of \eqref{eq:exterior}, a nonempty $V$ costs at least
$3|V|-|V|-3(|V|-1)/2\ge2$. Each edge within $U$ costs at least
$2b-1-\lfloor2c/3\rfloor\ge3$.
Thus in either case all rows are full and $e=0$.
As $W+1=3<b$, their contacts lie in $A$. We finish this case below.

If $d=1$, then $G\ge b-2$ and $\tau+\beta\le1$. We have
$w\ge w_*-1/b$, hence $w\ge7$. The same costs show that at least
$w-2\ge5$ rows are full. The set $A$ is a full alternating side
with one position removed. Each full row misses only one of the $b+1$
positions on that side by \cref{lem:loss}. Select $r=\ell+2$ such
rows. For any translate of the pattern on this side, each selected row
sees at least $r-1$ positions. The only possible Hall obstruction is
a common omission among all $r$ rows. Of $b+1$ translates at most
$r\le4$ contain a specified position, so some translate works.

\step{The case $t=3$}
Here $q=4,\ell=1$. If $d=1$ or $2$, then $G\ge3(b-2)/2$,
so $\tau+\beta\le4$. Every active pair costs at least two and every
inactive row costs at least $b-1$. Since $w\ge w_*-4/b$,
at least $w-4\ge5$ rows are full. For $d=1$ there is one gap of
five edges. Outside $A\cup I\cup J$ there are only two consecutive
positions in this gap. A full row sees at most one of them and so
misses at most one position on the alternating $b$-arc $A$.
For $d=2$ there are gaps of three and four edges. Inserting the
midpoint of the latter gives an alternating arc of $b+1$ positions.
Again each full row misses at most one position there. In either
case the shortest-pair pattern of \eqref{eq:three} has at least
$(b+1)/2\ge4$ translates on the arc. At most three hit a common
omission, so three full rows suffice by Hall's theorem.

If $d=3$, let $M_A$ count missing pairs of $C$ incident with $A$,
counted once each. Now $I\cup J=C\setminus A$, so \cref{lem:loss}
and \eqref{eq:tau} give
\[
 M_A/2+\tau+\beta\le5/2 .
\]
In particular $\tau\le2$. No inactive row is possible. A row of degree
at most four costs at least three unless it belongs to an active pair
at $b=7$ of degrees four and seven. This pair violates $2\cdot7+4>17$
in \cref{lem:space}. Every row thus avoids $I\cup J$, since $W+1=4$.
All spokes end in $A$, and $e\le\tau$ since active pairs cost at
least two. There are at most $M_A+\tau+e\le5$ missing representative
edges incident with $A$.

\step{Completion in the two dense cases}
Let $X=V(R)\setminus A$. At least $S(n)-B_b(n)\ge2$ colors occur
in the complete host on $X$. Take a rainbow triple there. Such a
triple exists because the edges of a complete graph are connected
by chains of incident edges. Ban its colors on the representative
cut between $A$ and $X$. At most seven pairs are missing in the
$t=3$ case, and at most two in the $t=2$ case. One endpoint of the
triple still sees a member of $A$, since $2b>7$. Use that endpoint
to continue the triple in one prescribed path.

Finish this path by $a_i-1$ alternating pairs, each consisting of a
vertex of $A$ followed by a vertex of $X$. The other paths alternate
with both endpoints in $X$. This uses all $b$ vertices of $A$ and
$\lambda=b+q-1$ further vertices of $X$. Assign the vertices of $A$
in any order respecting the first continuation. Write $m=n-b-3$
for the number of free vertices of $X$. A set of $j$ free positions
violating Hall's condition requires at least $j(m-j+1)/2$ missing
pairs, since a missing edge can obstruct at most two positions.
This is at least $m/2$ for $1\le j\le\lambda\le m$.
For $t=3$, $w\ge w_*-2/b$ gives $m=b+w\ge16$. For $t=2$,
$\beta=0$ gives $m=b+w-1\ge11$. Both contradict the respective
missing-pair bounds. The selected edges form a rainbow copy of $F$,
which proves \cref{prop:small}.\hfill$\square$

\section{Five or more paths of order at least five}\label{sec:long}

\begin{proposition}\label{prop:long}
Suppose $q\ge5$ and $a_i\ge2$ for all $i$. Then \eqref{eq:main}
holds for all $n\ge N$.
\end{proposition}
We prove this proposition in Sections~\ref{sec:long}--\ref{sec:five}
by induction on $q$, simultaneously for all host orders. Put
\[
 d=b-2q\ge-1,\qquad c=2b+t,\quad 2\le t\le q,\qquad \ell=q-t.
\]
Here and below $d$ replaces the local run count in \cref{lem:loss}.
The case $q=5$ uses no induction. For larger $q$ we use a predecessor
only if $F$ has a component of order five. When $d\le q-2$ at least
$q-d-1$ components have this order. When $d=q-1$ its absence means
$F=qP_7$. We treat this family and $b\ge3q$ directly.

The main construction chooses $b$ vertices of $C$ for alternating
positions of the paths. A rainbow triple outside this set supplies
the other two edges. We first prove that enough exterior rows have
their contacts on the same part of $C$. The proof then reduces to
assigning distinct rows to the gaps and ends of an ordered list.

\subsection{Deletion and common neighbors}\label{sec:project}
Suppose $q\ge6$ and $F$ contains a $P_5$. Put $F'=F-P_5$.
The predecessor has parameters $q-1,b-2,k-5$ and the host $n-5$
has exactly $n-N$ spare vertices. We have
\[
 S(n)-S_{F'}(n-5)
 =\min\{5k-15+\xi,\ 2n+3b-9+\beta\}\ge2n+3b-9 .
\]
For the first entry the slack is minimized at $n_*$, where
it is $2b+q-5-q(q-1)/b>0$. This comparison allows a change of branch.

\begin{lemma}\label{lem:project}
Take $a$ vertices of representative degree at most $b$ and a disjoint
set of $J$ possible neighbors. Join two of the $a$ vertices if they
have at least two common neighbors in that set. The resulting graph
is a matching. The number of representative edges between the sets
is at most
\begin{equation}\label{eq:project}
 J+\sqrt{J^2+Ja(a-1)} .
\end{equation}
\end{lemma}
\begin{proof}
Suppose $x,y,z$ are three vertices in this order on a path in the
auxiliary graph. The pairs $x,y$ and $y,z$ have common-neighbor sets
$U,V$ of size at least two each. If $|U\cap V|\ge2$, use the six
representative edges of a $K_{2,3}$. Otherwise choose distinct
$u\in U,v\in V$ so that the path $x,u,y,v,z$ avoids the host color
of $zx$. Indeed that color eliminates at most one vertex of $U\cup V$,
and $|U\cup V|\ge3$. The host edge closes a rainbow five-cycle.

In both cases delete the five vertices and merge the colors of the
chosen graph into one on the remaining host. At most
$2n-3+3(b-2)$ representative edges are removed, and at most one of the
merged colors, that of the closing edge, could still have a representative.
Thus the surviving representatives retain distinct colors and the
induction hypothesis supplies $F'$. At most one original color of the
chosen graph occurs in $F'$. Removing any one edge from either graph
leaves a spanning path, giving $F$.

For a vertex $z$ on the side of order $J$, write $d_z$ for its degree
to the other side. It accounts for at least $d_z(d_z-2)$ ordered
pairs other than matching partners. Each such pair occurs at most
once. Thus $\sum d_z(d_z-2)\le a(a-1)$, proving \eqref{eq:project}
by Cauchy--Schwarz.
\end{proof}

\subsection{Counting at the transition}
In Sections~\ref{sec:long}--\ref{sec:five} set
$n_0=\max\{n,\lfloor n_*\rfloor\}$ and append $n_0-n$ isolated
vertices to $Y$ for counting. Throughout these sections write
\[
 w=n_0-c,\quad s=n_0-N=w-\ell-2,\quad
 \beta=\cb k-B_b(n_0)+\xi,\quad
 w_*=\frac b2+q-\frac12+\frac{q(q-1)}{2b}+\ell .
\]
Thus $\beta=b[w_*-w]_+$, $\xi=b[w-w_*]_+$, and
$e(R)=B_b(n_0)+2+\beta$. The identities of \cref{sec:cycles} are
unchanged. All actual components, colors and degrees are those of
the original representative. Only actual vertices are used for
the bridge argument and the predecessor, and all added vertices
are discarded before the packing. A zero row may be included in
\eqref{eq:project}, since it has no common neighbor with any other row.

We will give several endpoint calculations. Unless otherwise specified,
an assertion about coefficients means expansion over the rationals in
the nonnegative variables indicated. For a quadratic $f$ on $[u,v]$
a lower bound follows from lower bounds on
$f(u), f(u)+(v-u)f'(u)/2,f(v)$. For a cubic use the four entries
\begin{equation}\label{eq:bernstein}
 f(u),\quad f(u)+(v-u)f'(u)/3,\quad
 f(v)-(v-u)f'(v)/3,\quad f(v).
\end{equation}
Indeed these are the coefficients in the Bernstein basis
$\binom ai x^i(1-x)^{a-i}$ of degree $a=2$ or $3$, with
$x=(z-u)/(v-u)$. The basis is nonnegative and sums to one.
For a single point only its value is needed. The source archive
includes exact arithmetic checks of the longer calculations.

\subsection{Closing the spokes of a single vertex}\label{sec:closure}
Let $x$ be an actual exterior row attaining the largest number of
contacts. In an auxiliary graph enlarge the neighborhood of $x$ in
$C$ and the graph on $C$ by the following rules until neither applies.
The degrees in the rules are current degrees into $C$.
\begin{itemize}
\item Add a missing spoke $xv$ if $d_C(x)+d_C(v)\ge c+2$.
\item Add a missing edge $uv$ on $C$ if $d_C(u)+d_C(v)\ge c+3$.
\end{itemize}
The following induced graphs remain non-Hamiltonian. They are the
graphs on $C\cup\{x\}$, on $C\cup\{x,y\}$, and on
$(C\setminus\{f\})\cup\{x,y\}$ for every other exterior row $y$ and
every \emph{current} nonneighbor $f\in C$ of $x$. This holds initially by
maximality of $c$. Deletion of $f$ costs at most one in the first
degree test and two in the second. A Hamilton cycle using an added
edge would open to a spanning path whose end degrees before the
addition sum to at least its order. It closes by the reversal argument
of \cref{lem:loss}. No such edge will be used in the packing.

In the rest of the proof $p$ is the final degree of $x$ in this
auxiliary graph. Define
\[
 A=N_C(x),\quad I=A^+,\quad B=C\setminus I,\quad
 T_0=B\setminus A,\quad W=c-2p=|T_0|.
\]
The three tests give the following facts by the splices in
\cref{lem:loss}. The set $A$ is nonconsecutive and $I$ is independent.
For $p\ge2$ any two members of $I$ have degree sum into $C$ at most
$c$. A row meeting $I$ or $A^-$ has at most $W+1$ contacts and at
most one contact in $I$. Indeed the single vertex omitted in that
splice is a successor or predecessor of a contact and hence a current
nonneighbor of $x$. The single-contact bound in $I$ also holds for
rows avoiding those sets.

From now on degrees and edge counts refer to $R$ unless explicitly
marked auxiliary. For $p\ge2$ set
\[
 E_I=\sum_{i\in I}(c/2-d_C(i)),\qquad
 \mathcal D=\overline e(B)+E_I,\qquad
 \overline e(U)=\cb{|U|}-e_R(U).
\]
We have $E_I\ge0$ and $D=L_p+\mathcal D$, where $D$ is the number
of missing pairs on $C$ and $L_p=p(c-p-1)/2$.

\begin{lemma}\label{lem:caps}
For $p\ge2$ the following bounds hold whenever the indicated
condition is satisfied.
\[
 \begin{array}{c|c}
 \text{Condition}&\text{Lower bound on }\mathcal D\\ \hline
 \text{always}&(p-4)W/4\\
 p\ge c/4,\ p\ge6 &(c-18)W/8\\
 p\ge c/4+3/2 &(c-10)W/8
 \end{array}
\]
Also $\mathcal D\ge(p-4)W/2-\binom W2$.
\end{lemma}
\begin{proof}
Work first in the final auxiliary graph, marking quantities there
by hats. Put $g=W/2$, $e_i=c/2-\widehat d_C(i)$ and let $M_i$ count
the missing pairs from $i\in I$ to $A$. At $z\in T_0$ write
\[
 u_z=2+\widehat{\overline d}_B(z)-\widehat d_I(z)
     =|B|+1-\widehat d_C(z)\ge0 ,
\]
where $\widehat{\overline d}_B(z)=|B|-1-\widehat d_B(z)$.
If $iz$ is absent, the second stopping rule gives
$u_z\ge g-1-e_i$. Summing over $T_0$ gives the exact identity
\begin{equation}\label{eq:capidentity}
 \widehat{\mathcal D}=(p-4)g+\sum_i M_i+
     \widehat{\overline e}(A)-\widehat{\overline e}(T_0)+\sum_z u_z .
\end{equation}
This gives the last assertion. Adding
$\widehat{\mathcal D}=\widehat{\overline e}(B)+\widehat E_I$
to both sides proves the first, since all the remaining terms are
nonnegative after combining the missing-pair counts.

For the stronger estimates, discard the smallest and largest $e_i$.
The remaining $p-2$ values are nonnegative and their sum is at most
$\widehat E_I$, by the pairwise degree-sum property. Choose a remaining
$i$ with $e_i+M_i\le(\widehat E_I+\sum M_i)/(p-2)$.
There are $g+e_i-M_i$ nonneighbors of $i$ in $T_0$, so for $g\ge1$
\[
 \sum_z u_z\ge(g+e_i-M_i)[g-1-e_i]_+
 \ge g(g-1)-g(e_i+M_i).
\]
It follows that $\widehat E_I+\sum M_i+\sum_z u_z$ is at least
$g(g-1)\min\{1,(p-2)/g\}$. When $p\ge c/4+3/2$ this is at least
$g(g-1)$, and when $p\ge c/4$ it is at least $g(g-5)$.
The corresponding bounds follow from the doubled identity.
For $g<1$ the first bound suffices. Finally
$\mathcal D\ge\widehat{\mathcal D}$ since the auxiliary graph only
adds edges and $I$ remains independent.
\end{proof}

\section{The number of contacts}\label{sec:contacts}
\subsection{Two exterior leaves when the cycle has order \texorpdfstring{$N-2$}{N-2}}
Suppose $t=q$, so $c=k$. By \cref{lem:wedge} an actual row $x$
has at least two contacts. All active rows are isolated in the exterior.
In fact every actual row is active. Otherwise an inactive row $y$ lies
in a different component from $C$. The color of $yx$ is represented
by a bridge, whereas every spoke at $x$ lies on a cycle. Follow $y,x$
by a spoke and the opened cycle to obtain a rainbow $P_N$.
Thus $e=0$.

We show that $t=q$ is impossible for $-1\le d\le q+3$. For this
test alone close only the spokes at $x$, with threshold $c+1$, and
use the resulting $p,A,I,B,T_0$ only in this subsection.
Only the first non-Hamiltonicity test is needed. In
\eqref{eq:capidentity} replace $2$ in $u_z$ by $1$ and $p-4$ by $p-2$.
Consequently
\[
 D\ge T(p):=\frac{p(c-p-1)}2+\frac{(p-2)(c-2p)}4 .
\]

For two distinct actual exterior rows let $A_1,A_2$ be their actual
contact sets in the cyclic group $\mathbb Z_c$. Certain differences
are forbidden in $A_2-A_1$. Indeed, trim one vertex from each of
two prescribed paths and arrange the trimmed paths and the other
paths around $C$. The missing vertices can be restored at either
end of each trimmed path. With $S_j$ the sum of the first $j$
original orders in any ordering, the forbidden differences include
\begin{equation}\label{eq:forbid}
 \begin{array}{ll}
 S_j+1 & 0\le j\le q-2,\\
 S_j-1 & 1\le j\le q-1,\\
 S_j-3 & 2\le j\le q .
 \end{array}
\end{equation}
For the first line take the last and first ends with $j$ intervening
paths. For the second use the first ends and include the first
trimmed path in the prefix. For the third use the first and last ends
of a prefix including both trimmed paths. Trimming a path of order
$u$ by two also forbids $\pm(u-3)$.

If all paths have the same order $u=5$ or $7$, then $uq\equiv2\bmod c$.
Adding three and multiplying by $u^{-1}$ sends the lists in
\eqref{eq:forbid} and the two extra differences to the interval
$[1,3q-1]$. An interval of $a$ consecutive residues added to a nonempty
set of size $h$ covers at least $\min(c,a+h-1)$ residues, by adding
one translate at a time. Since the forbidden translates of $A_1$
avoid $A_2$, the mean degree of the rows is at most $q$ for $qP_5$
and $2q$ for $qP_7$.

If $d=0$, then $c=5q$ and the orders are $7,5,\ldots,5$.
The two shortened paths of orders five and seven exclude all residues
$1,4\bmod5$ by varying the number of intervening paths of order five
and the chosen ends. Two shortened paths of order five exclude
$7+5j$ for $0\le j\le q-3$ and their negatives. The remaining
differences are multiples of five or $\pm3$. Two distinct contacts
in one residue class force the other row into that class. If it has
at least two contacts, both rows then have at most $q$ each. If it
has one, the first has at most $q+2$. If neither repeats a residue
both have at most five. In all cases the mean is at most $q$.

Suppose now $1\le d\le q+3$ and the orders are not uniform. They
include a five or a seven, since $b+1\le3q+4<4q$.
Let $\mathcal F$ be the set of forbidden differences. The three
lists in \eqref{eq:forbid} have $3q-3$ distinct entries in $[1,c-1]$,
as consecutive prefix sums differ by at least five. The two extra
differences from a shortest path are distinct from the lists.
Order the paths so that the second and fourth orders both differ
from the third. For each of the prefix boundaries $2,3$ separately
interchange its two adjacent paths. The triple of entries for that
prefix changes by a nonzero even shift and remains strictly between
the unchanged neighboring lists. At least one new entry occurs in
each interchange. These entries have opposite parity and lie away
from the two extra differences. Hence $|\mathcal F|\ge3q+1$.

Let $U_0$ be the stabilizer of $A_2-A_1$ and let $v$ be its index.
Kneser's addition theorem \cite{DeVos} and disjointness give
\[
 |A_1|+|A_2|\le c-|\mathcal F+U_0|+|U_0|.
\]
For $v\ge12$ the mean is at most $U=(13c-36q-12)/24$.
For $v\le11$ reduce the differences modulo $v$. A five gives
$\pm1,\pm2,\pm4,\pm6$ and a seven gives $\pm1,\pm4,\pm6,\pm8$.
For $v=1$ the forbidden image is the whole group. For $2\le v\le11$
the first list occupies at least $v/2+1$ residues, as does the
second except at $v=7$. In that exception, if no five occurs,
$c\ge7q-2$ and the mean is at most $2c/7\le U$.
We may thus use $V=\max\{c/4,U\}$ in the nonuniform case with $d\ge1$.

Take $V=q$ or $2q$ in the earlier cases as appropriate. Averaging
over pairs of actual rows gives $T\le\min(p,V)w$ in the notation
of \eqref{eq:surplus}. As $V\le b$, compare at $w_*$. Concavity
reduces
\[
 T(p)+2-\min(p,V)w_*>0
\]
to $p=2,V,c/2$. Here are explicit coefficient checks. Multiply by
$576b$, put $x=q-5$, and use $y=d-1$ for the last two rows. The
constant coefficients are
\[
\begin{array}{c|rrr}
 (d,V)&2&V&c/2\\\hline
 (-1,q)&9216&19152&61272\\
 (0,q)&17280&47520&123120\\
 (q-1,2q)&61056&127872&62352\\
 (1+y,c/4)&26496&59328&80712\\
 (1+y,U)&26496&62127&89352
\end{array}
\]
The other coefficients are nonnegative except in the last two
entries of the last row. At $U$ absorb $-52y^3$ using $y\le x+7$
against $176xy^2+1108y^2$. At $c/2$ the polynomial decreases in $y$,
and at $y=x+7$ it is $22488+4080x+192x^2+24x^3$.
This contradicts \eqref{eq:surplus}. In particular the comparison
uses the exact real $w_*$ even at $d=-1$, $q=5,6$, since the
single-vertex closure here uses threshold $c+1$.

\subsection{Contact bounds for shorter cycles}\label{sec:precaps}
Return to the closure of \cref{sec:closure}. Set
\[
 a=c/4,\qquad u=c/3+1/2,\qquad h_0=a+\ell .
\]
We prove $p>\max\{h_0,u\}$. In this subsection a row is called large
if its actual cycle degree exceeds $a$. An exterior component has
at most two large rows, and if it has two their edge is a bridge.
Indeed any path of order at least three between them violates the
gap argument of \cref{lem:space}. In particular a triangle of large
rows is impossible.

For $\ell\ge1$ a component of order $v$ has at most $\ell(v-1)$
edges by the circumference bound. If it has two large rows the
bridge improves this to $\ell(v-2)+1$. Consequently a component
with zero, one or two large rows contributes to $T+e$ at most
\[
 h_0v-\ell,\qquad h_0v-\ell+p-a,\qquad
 h_0v-2\ell+1+2\min\{p-a,c/3-a\},
\]
respectively. The last estimate uses the degree sum of adjacent
rows. These bounds also show that $T+e\le pw$ once $p>\max(h_0,u)$.
For $\ell=0$ use $T+e\le pw$ directly.

Here are the details of the comparisons. Write
\[
 f=\ell c+\cb\ell+2,\quad
 Q_1=(p-4)W/4,\quad Q_2=(c-18)W/8,\quad Q_3=(c-10)W/8.
\]
For a bound $T+e\le vw-z$, test the positive margin
\begin{equation}\label{eq:premargin}
 f+L_p+Q-vw_*+z.
\end{equation}
All slopes used below are at most $b$. If $p\le1$ omit $L_p+Q$
and take $v=1+\ell,z=\ell$. In the table a pair of endpoints means
both are tested, by concavity in $p$.
\[
\begin{array}{c|c|c|c}
 p & Q & v & z\\\hline
 2,4 & 0 &p+\ell&\ell\\
 4,a & Q_1&p+\ell&\ell\\
 a,a+3/2 & Q_2&h_0&\ell-2(p-a)\\
 a+3/2,h_0 & Q_3&h_0&0\\
 a+3/2,u & Q_3&p+1/2&0
\end{array}
\]
The last three rows apply for $\ell\ge2$. For the third row the
component savings are nonnegative and at least $\ell-2(p-a)$ in
total, since $\ell\ge2$ and $p-a\le3/2$. For the last two rows
use slope $\max\{h_0,\min(p,c/3)+1/2\}$ while $p\le\max(h_0,u)$.
If $p\ge a$ is integral, $p\ge6$ as $c\ge20$ except possibly
$c=20$ and $p=5$. At that endpoint the basic cap suffices
since $Q_1\ge Q_2$ there.

For clarity, the coefficients of $\ell^2$ in the margins at
$p\le1,2,4,a$ in the first comparisons are
$-3/2,-3/2,-3/2,-9/8$. The six coefficients in the last three rows
are $-35/32,-35/32,-35/32,-51/32,-3/32,-1/72$.
Multiply by $144b$, take $\ell=2,q-2$ and expand in $q-5$
with $d=-1,0$ or $d=1+y$. All coefficients are nonnegative
and the constants are positive. For $\ell=0$ only $d\ge q+4$
remains. Use $v=p,z=0$, testing $2,4,a,a+3/2,u$ with the
same applicable caps and $d=q+4+y$.

\step{The case $\ell=1$}
For $p\le a$ use the first comparisons unchanged. For $a\le p\le u$
use $v=\max(a+1,p+1/2)$, $z=0$. Test both expressions with $Q_2$
at $a,a+3/2$, and $p+1/2$ with $Q_3$ at $a+3/2,u$.
The same coefficient test at $\ell=1$ proves the bounds for $d\ge1$.
For $d=-1,0$ the comparisons up to $a$ hold except that for
$d=-1,q=5$ one takes the integer endpoint $p=5$.

Suppose $q\ge6$ and $d=-1,0$. Every active component is a star.
A row of degree above $b$ with at most $u$ contacts uses at least
$b-u+1$ inactive leaves. If there are $z$ such active rows, at most
$w-z(b-u+2)$ other active rows remain. Apply \cref{lem:project}
to these rows with $J=c$. Convexity in $z$ gives
\[
 T\le\max\{c+\sqrt{c^2+cw(w-1)},\quad 2c+uw/(b-u+2)\}.
\]
Both entries plus $w$ increase with slope less than $b$. Thus
compare at $w_*$, using $e\le w$. With $A_0=f+L_p+Q-w_*$,
the three expressions
\[
 A_0-c,\quad (A_0-c)^2-c^2-cw_*(w_*-1),\quad
 (A_0-2c)(b-u+2)-uw_*
\]
have positive constant terms and nonnegative coefficients after
clearing denominators at the indicated endpoints for $Q_2,Q_3$.
Use $q-7$ for $d=-1$ and $q-6$ for $d=0$.

For $d=-1,q=6$ the same test applies at $w=14$ with $\xi=7$
added to $A_0$ and to the required count, and hence for $w\ge14$.
At $w=13$, take $p=7,8,9$ directly in \eqref{eq:premargin},
using $w$ in place of $w_*$, to get $75/8,23/8,9/8$.
For $q=5,d=-1$ use $p=5,6,7$ at $w=11,12$, adding $\xi$.
The margins are respectively $(2,5/2,5/2)$ and $(4,4,3)$.
For $q=5,d=0$ take $p=6,7,8$ at $w=11,12$, with margins
$(9,7,13/2)$ and $(7,9/2,3)$. At $p=a$ one may use
$v=a+1,z=0$. This proves the asserted contact bound.

\section{Keeping enough exterior vertices}\label{sec:rows}
Write
\[
 \begin{gathered}
 p=b+r,\quad W=t-2r,\quad Z=t-r,\quad |B|=b+Z,\quad
 \mu=(b+Z)/2,\quad g=W/2,\\
 \alpha=(d+t+3r)/2,\qquad \gamma=\alpha-r,\qquad
 \eta=\mu-W=\alpha+\ell,\\
 D_t(r)=\frac{bt+t(t-1)-r(t-1)+r^2}{2}+rw-2,\qquad
 A_t(r)=D_t(r)-\beta-(c-10)W/8 .
 \end{gathered}
\]
We prove the two bounds $r\ge-t/3$ and $L<s$, where $L$ will count
exterior rows having at most $\mu$ contacts. For the induction range
$q\ge6$, $-1\le d\le q-1$ with an actual $P_5$ we also prove $r\ge1$.

\subsection{The lower bound on \texorpdfstring{$r$}{r}}
By \cref{sec:precaps}, $T+e\le pw$ and $p>u=c/3+1/2$.
Hence \eqref{eq:surplus} and \cref{lem:caps} give
\begin{equation}\label{eq:rtest}
 (c-10)W/8\le\mathcal D\le D_t(r)-\beta,\qquad A_t(r)\ge0 .
\end{equation}
For $r\le0$ the right side of the second inequality is largest
at $w=w_*$, by $-b\le r\le0$. More generally, whenever the coefficient
of $w$ lies in $[-b,0]$ before subtracting $\beta$, we may make this
same substitution to get an upper bound. We denote it by a star.
The function $A_t^*(r)$ is increasing for $b+r>u$, as follows
from its derivative $r+w_*-(t-1)/2+(c-10)/4$.

For $\ell\ge1$ test $r=-t/3$. The expression is convex in $t$.
At $t=2$ the coefficients of $144b A_t^*(-t/3)$ are negative
where nonzero in $x=q-5$ and $y=d-1$ for $d\ge1$ and also for
$d=-1,0$ separately. At $t=q-1$ for $d\ge1$ the polynomial is
\[
 -512+144x-66x^2-20x^3-400y-116xy-48y^2-22x^2y-12xy^2<0 .
\]
When $\ell=0$ we have $d\ge q+4$. Test $r=-(t+1)/3$ with $t=q$.
All coefficients are nonpositive in $q-5,d-q-4$ with negative
constant. Integrality then gives $r\ge-t/3$.

For $d=-1,0$ the test at $t=q-2$ is negative by the same expansion.
At $t=q-1$ use $r=-(t+1)/3$, or $r=-t/3$ for $q\ge9$.
The constant terms in these three tests are respectively
$-3870,-4704,-224$ for $d=-1$ and $-4500,-5920,-1152$ for $d=0$,
using $q-9$ in the last test. All higher coefficients are nonpositive.
Only $q=7,t=6,r=-2$ needs attention. For $d=-1$ we have
$w_*=203/13$ and $A_t^*(-2)=7/26$. Using $w=15,16$ excludes both
branches. For $d=0$ equality requires $w=16$ and $T+e=pw$.
Here $p=12,c=34$. Every inactive row costs at least $p-1$ in this
last bound, and an active pair costs at least one by
\cref{lem:space}. Thus all rows have twelve contacts and no exterior
edges. The contacts avoid $I$ by \cref{sec:closure}, so they lie
in $B$ of size $22$. Every two rows have two common neighbors,
contradicting \cref{lem:project}. We have proved
\begin{equation}\label{eq:rrange}
 -t/3\le r\le t/2,\qquad r\ge-(t-1)/3\quad(d=-1,0).
\end{equation}
In particular $\alpha\ge0$ and $\eta\ge1$.

\subsection{The two counts on exterior rows}
Call a row high if its actual cycle degree exceeds $\mu$ and low
otherwise. Let $L$ count the low rows, including the added isolates.
The contacts of each high row lie in $B$ and avoid $A^-$, since
$W+1\le\mu$. Two high rows cannot be in the same exterior component.
Indeed a path on at least three vertices between them would give
combined cycle degree at most $c/2$ by the gap argument of
\cref{lem:space}. If they are adjacent, list $B$ cyclically.
Consecutive entries have distance at most two on $C$. Whenever both
rows see an entry, neither sees the next one. Their combined number
of contacts is therefore at most $|B|=2\mu$, again impossible.

Define
\[
 \Pi=\sum_{\rm low}(\mu-d_C(y)),\qquad
 \Psi=\Pi+\ell L-e,\qquad \Delta_y=p-d_C(y),\qquad
 \Delta=\sum_{\rm high}\Delta_y .
\]
For $\ell\ge1$ an exterior component of order $v$ has at most
$\ell(v-1)$ edges and at least $v-1$ low rows. For $\ell=0$ the
exterior has no edges. Thus $\Psi\ge\Pi\ge0$. Substituting
$T=p(w-L)-\Delta+\mu L-\Pi$ into \eqref{eq:surplus} gives
\begin{equation}\label{eq:energy}
 \mathcal D+\alpha L+\Psi+\Delta=D_t(r)-\beta,
 \qquad \alpha L+\Psi+\Delta\le A_t(r).
\end{equation}
Each added isolated vertex increases the left side of the identity
by $\alpha+\mu+\ell=p$, as required.

We will also need
\begin{equation}\label{eq:weighted}
 \sum_{\text{active low }y}d_{R[Y]}(y)\le\ell L .
\end{equation}
For $\ell=1$ each component meeting an active row is a star centered
at that row, with two active ends possible on a single edge.
For $\ell\ge2$, take a component of order $v$ containing an active row.
If it has no cycle of order $\ell+1$, its degree sum is at most
$\ell(v-1)$ by \cref{lem:space} and Erd\H os--Gallai. Otherwise fix
such a cycle. Every active row is on it, since a path from any active
row outside it could be extended around the cycle. For $v=\ell+1$
the bound follows by degree count. If $v>\ell+1$ a cycle vertex
has a neighbor off that cycle. Both its cyclic neighbors are inactive
since either one can start a path around the cycle ending at the
attachment, followed by the extra neighbor. At most $\ell-1$ active
rows remain and each has degree at most $v-1$. This proves
\eqref{eq:weighted}, the case $\ell=0$ being immediate.

Here is a convenient form of \cref{lem:project} when that lemma applies.
For any $a$ exterior rows of actual degree at most $b$, count contacts
in $B$, allowing one further contact per row in $I$. With $J=|B|$,
twice the sum of $\mu-d_C(y)$ over these rows is at least
\begin{equation}\label{eq:tangent}
 (J-2)a-2J-2\sqrt{J^2+Ja(a-1)}
 \ \ge\ (J-3/2)a-a^2/2-9J/2=:\mathcal P(J,a).
\end{equation}
The first expression increases with real $a\ge0$ since its derivative
is at least $J-2-2\sqrt J>0$ for $J\ge9$. Thus one may substitute
a real lower bound on $a$ \emph{before} taking the tangent to the
square root at $4J^2$. We use this order of operations below.

\subsection{Using the five-vertex predecessor}\label{sec:charge}
Assume $q\ge6$, $d\le q-1$ and a five-vertex path occurs. We have
$\ell\ge1$. Suppose $r\le0$. At most two high rows of total degree
at most $b$ can have at least $\mu+1$ contacts, by \cref{lem:project}
on $B$. Every other high row of total degree at most $b$ pays at
least $\alpha+\ell-1/2$ through $\Delta_y$.

A high row of total degree above $b$ has at least $1-r+\Delta_y$
exterior neighbors. All these neighbors are low and the sets are
disjoint for distinct high rows. With only one neighbor we have
$r=\Delta_y=0$, and the neighbor contributes at least $\eta$ to
$\Pi$ by \cref{lem:space}. With at least two neighbors, each pair
contributes at least $2\mu-c/2=g$ to $\Pi$, by the common-neighbor
bound. Each individual neighbor also contributes at least
$\eta-2\Delta_y$, by the adjacent-row bound. Combining these counts
with the high row's own deficit gives at least
\[
 \max\{2\eta-3\Delta_y,\ \Delta_y+(1-r+\Delta_y)g/2\}.
\]
This pays $\alpha$. For $d\le0$ use $g\ge\alpha$. In general use the
first bound if $3\Delta_y\le\alpha+2\ell$. Above that point the
second suffices because
\[
 \alpha(g-4)+2\ell(g+2)+3(1-r)g\ge0.
\]
For $g<4$ use $\alpha\le t+\ell/2$ and $t\le2g$ to bound the
left side below by $g(2g-5)+\ell(5g/2+2)>0$.
Consequently
\begin{equation}\label{eq:residual}
 0\le A_t(r)-\alpha(w-2).
\end{equation}
This bound retains two exceptions. An inactive row saves at least
$\mu-\alpha=q-2r$ more, even if used to pay for a high row.

The upper bound in \eqref{eq:residual} is largest at $w_*$ and convex
in $r$. For $d\ge1$ take $r=-t/3,0$, then $t=2,q-1$ by convexity.
After multiplication by $144b$ the four constants in $q-6,d-1$
are $-26128,-11830,-28512,-17010$, with all other coefficients
nonpositive. For $d=0$ take $r=-(t-1)/3,0$ instead. The corresponding
constants are $-12216,-1488,-13392,-5616$.

For $d=-1$ use $w_*=9q/4-9/8+\ell-1/(8b)$. With $l=\ell-1$ the
two upper bounds at $r=-(t-1)/3,0$, multiplied by $144$, are
strictly less than
\begin{equation}\label{eq:minus}
 \begin{aligned}
 &-232+242t-10t^2+(204-132t)l,\\
 &-261+297t-36t^2+(234-162t)l .
 \end{aligned}
\end{equation}
Here replacing $\gamma/(8b)$ by $1/8$ accounts for the rounding.
Only the second test is needed for $t=2,3$ by integrality.
For $\ell\ge3$ the relevant bounds are negative, using $q\ge6$.

If $\ell=2$, then $t\ge4$, the second bound is negative and
the first is at most $274.5$. For $r\le-1$ each nonexceptional
high row pays at least $3/2$ extra, by the preceding estimates.
An inactive row or two nonexceptional high rows therefore suffice.
Otherwise $L\ge w-3$ and all rows are active. By
\cref{lem:space} and the Erd\H os--Gallai path bound, $e\le\ell w/2$.
Thus $2L-e\ge w-6>274.5/144$.

If $\ell=1$ and $r=0$, the second bound is at most $324$.
When all rows are active, each nonexceptional high row saves at
least $1/2$ and $e\le w/2$. The additional saving is at least
$(w-L-2)/2+[L-w/2]_+\ge w/4-1\ge324/144$ since $w\ge13$.
An inactive row suffices by itself.
For $r\le-1$ the first bound is less than $9\cdot144$, and less
than $6\cdot144$ at $q=6$. An inactive row pays this. Otherwise the
exterior is a matching and all rows have total degree at most $b$.
Apply \eqref{eq:tangent} to $2q$ of them, possible since $w\ge2q$.
For a high row $\Delta_y-\alpha=\mu+\ell-d_C(y)$, so the additional
twice-deficit is at least
$\mathcal P(3q-1,2q)=4q^2-37q/2+9/2>18$.
This contradicts \eqref{eq:residual} in the last case. Hence
\begin{equation}\label{eq:positive}
 r\ge1 \qquad(q\ge6,\ d\le q-1,\ P_5\text{ a component}).
\end{equation}

\subsection{Enough rows remain}\label{sec:retain}
We prove $L<s$, postponing only $q=5,d=-1,0$ to \cref{sec:five}.
If $L\ge s$, \eqref{eq:energy} gives
\begin{equation}\label{eq:order}
 \Psi+\Delta\le A_t(r)-\alpha s=:Q(r).
\end{equation}
This expression has slope $-\gamma$ before subtracting $\beta$,
so its maximum is bounded by $Q^*(r)$. It is convex in $r$.

For $d\ge1$ use $r=-t/3,t/2$. At the first endpoint
$144b Q^*$ is convex in $t$ and has nonpositive coefficients with
negative constant at $t=2,q-1$ in $q-5,d-1$. At the second endpoint
put $z=t-2$ and $l=\ell-1$. When $\ell\ge1$, the same polynomial
is at most
\[
 144+504z-180z^2-90z^3-1440l<0
\]
since $z+l\ge2$. The omitted coefficients in $z,l,d-1$ are
nonpositive. If $\ell=0$ both polynomials at $t=q$ have negative
constant and nonpositive remaining coefficients in $q-5,d-q-4$.

Now $d=-1,0$ and $q\ge6$. By \eqref{eq:positive} use $r=1,t/2$.
If an inactive row occurs, $\Psi\ge\mu$. If all rows are active,
the path bound gives $\Psi\ge\ell(s-\ell-2)/2$. Thus it suffices
to check negativity of
\[
 Q^*-\mu,\qquad Q^*-\ell(s_*-\ell-2)/2,\qquad s_*=n_*-N .
\]
In the second expression the slope before subtracting $\beta$ is
$-\gamma-\ell/2\in[-b,0]$, so the same comparison at $n_*$ applies.
For $d=0$ use $2\le t\le q-1$ and for $d=-1$ first use
$2\le t\le q-2$. These expressions are convex in $t$ except for
the first one at $r=t/2$. The endpoint checks after multiplication
by $144b$ have nonpositive coefficients and negative constants
in $q-6$ for $d=0$, and in $q-7$ for $d=-1,q\ge7$.
For the exception with $d=0$ the middle quadratic coefficient
of the Bernstein test is $-27x^3-504x^2-3267x-7290$, $x=q-6$.
For $d=-1$ put $x=t-2,y=\ell-2$. The exceptional polynomial is
\[
 -90x^3-144x^2y-72x^2-54xy^2-18xy+900x
       -72y^2-216y+144 .
\]
For $x\ge3$ use $y\ge0$ and for $x=0,1,2$ use $y\ge3-x$.
At $q=6,d=-1$ the largest unscaled test value over
$t=2,3,4$ is $8/11$, attained at $t=4,r=2$.
Here $s_*=10+4/11$. Passing to the floor subtracts
$(b-\gamma)4/11$ or more, and passing to the next integer
subtracts $\gamma\,7/11$ or more. For $t=3,4$ we have
$\gamma\ge3/2$ and both corrections suffice. At $t=2$ the
uncorrected tests already give at most $-4/11$.

For $d=-1,\ell=1$, two inactive rows are impossible since
$Q^*-2\mu<0$ at both endpoints. With at most one inactive row,
the star description makes the exterior a matching. All low rows
have actual degree at most $b$. We have $L\ge s\ge2q-2$ and
$J=b+t-r\ge(5q-3)/2$. By \eqref{eq:tangent},
\[
 2\Pi\ge\mathcal P((5q-3)/2,2q-2)
     =3(q-6)^2+71(q-6)/4+37/4 .
\]
But $e\le(w+1)/2$ and
\[
 Q^*-(s_*-3)/2\le5958/(144\cdot11)<37/8-1/2.
\]
For the last comparison the two polynomials after scaling by $144b$
have respective constants $1638,5958$ and all higher coefficients
nonpositive in $q-6$. Since $\Psi\ge\Pi+(s-4)/2$, this is a
contradiction. The order condition is proved in the stated range.

\section{Assignment of the alternating vertices}\label{sec:assignment}
In this section assume $L<s$. In particular every added isolate
is discarded. The remaining vertices and edges belong to the original
representative.
\subsection{Selecting the vertices in alternating positions}
Choose $H\subseteq B$ of size $b$ to minimize $E=e_R(X)$, where
\[
 Z_0=B\setminus H,\qquad X=Z_0\cup I\cup\{\text{high rows}\}.
\]
We have $|Z_0|=Z$, and $X\setminus Z_0$ is independent. Thus every
edge of $R[X]$ meets $Z_0$. Write $\mathcal M$ for the number of
missing pairs of $R[H\cup X]$ incident with $H$, counting each once.
Put
\[
 \lambda=b+q-1,\quad M=s+\lambda,\quad m=M-L,\qquad |X|=m+3 .
\]
Deleting the $L$ rows loses $\mu L-\Pi+e$ edges, so
\begin{equation}\label{eq:cover}
 \mathcal M+2+\beta+\gamma L+\Psi=E
 \le Z\min_{h\in H}d_X(h).
\end{equation}
For the inequality, replacing $h\in H$ by $z\in Z_0$ shows
$d_X(z)\le d_X(h)-\mathbf1_{hz\in E(R)}$. Sum over $Z_0$.

When $r\le0$ we have the second bound
\begin{equation}\label{eq:average}
 2E\le Z(m+6-p)+2\bigl(\cb{|B|}-e_R(B)\bigr).
\end{equation}
Indeed $Z\le W=|B\setminus A|$. Choose a uniform $Z$-subset $Z_1$
of $B\setminus A$ as a trial value of $Z_0$. In a gap of length $g$
between consecutive contacts of $x$ there are $g-2$ positions of
$B\setminus A$. The last such position belongs to $A^-$. Thus each
high row sees at most $\lfloor(g-2)/2\rfloor$ of them, by
nonconsecutiveness. Its expected number of contacts in $Z_1$ is
at most $Z/2$. For $v\in Z_1$ the stopping rule gives
$d_C(v)\le |B|+1$. Hence $d_I(v)\le 2+|B|-1-d_B(v)$.
The sum of the missing degrees in $B$ over $Z_1$ counts missing
pairs within $Z_1$ twice. Adding $e_R(Z_1)$ therefore gives
\[
 e_R(Z_1,I)+e_R(Z_1)\le 2Z+\cb Z+\cb{|B|}-e_R(B).
\]
Add the expected high-row contribution $Z(w-L)/2$ and use
$m+3=|B|+w-L$ to obtain \eqref{eq:average}.

\subsection{Starting and finishing the alternating paths}
We have $m\ge\lambda+1$. A rainbow path $u,v,z$ on three vertices of $X$
can begin component $i$ if $z$ sees the first of its $a_i-1$ assigned
vertices of $H$. All other components use $a_j$ vertices of $H$.
Within each component assign the vertices of $H$ in consecutive order
in a list, with one free position between successive vertices.
Add a free position at both ends of each component except at the
end already occupied by $z$. This requires exactly $b$ vertices of
$H$ and $\lambda$ free positions. Fill these positions from
$X\setminus\{u,v,z\}$, each by a distinct neighbor of the one or two
specified adjacent vertices of $H$.

If $R[X]$ is a matching, then $2\le E\le Z$ by \eqref{eq:cover}, and
a rainbow triple exists in the complete host on $X$. Ban its colors
on the representative cut. At most $\mathcal M+2\le Z$ pairs are
now missing, so either endpoint can enter $H$. The ordinary Hall
argument of \cref{prop:small} applies since
$2Z\le8q/3<b+q\le m$. This finishes the matching case.

Otherwise we use a triple in $R[X]$. Every prescribed set of $Z$
vertices of $H$ contains a neighbor of an endpoint of such a triple.
Indeed if there are $a$ possible endpoints, a set failing this test
would give $\mathcal M\ge Za$. Every vertex of $Z_0$ has degree
at most $a$ in $X$, since a vertex of degree at least two has all
its neighbors among the possible endpoints. Thus $E\le Za$,
contrary to \eqref{eq:cover}. This proves the prescribed-start rule.

Call the vertices of $H$ hubs and rank them by nondecreasing degree
into the whole of $X$, \emph{before} removing the triple.
Use the following orders.
\begin{enumerate}
\item For $d=-1,0$ use the triple on a longest component.
When $d=-1$ there is one single hub and $q-1$ pairs of hubs.
Choose the single hub among the first $q$ ranks by the prescribed-start
rule, since $Z\le q$. Pair the remaining hubs by opposite ranks.
For $d=0$ there are $q$ pairs, so any eligible hub can start its
own pair after orienting it. Here too $Z\le q$.
\item For $d\ge1$ use the order
\begin{equation}\label{eq:zigzag}
 1,\ b,\ 2,\ b-1,\ 3,\ b-2,\ \ldots
\end{equation}
cut into consecutive blocks. If $Z\le q$, start a longest component
with the triple. Moving its block through the $q$ possible places
among the other blocks gives $q$ distinct possible first hubs.
If $Z>q$, use a shortest component. If its reduced block has at
least two hubs, its possible left and right ends give $2q$ different
ranks. Indeed every other block has more hubs than the distance
between the two ends. Either orientation is allowed, and $2q>Z$.
If the reduced block is a singleton, choose its hub first and order
the remaining $b-1$ hubs as in \eqref{eq:zigzag} with their own ranks.
\end{enumerate}
Here $Z\le q$ in the first case by \eqref{eq:positive} or by
$q=5,t\le4,r\ge-1$. The order used in the second case requires no
adjacency between the last and first ranks.

Let $R_0$ be the minimum hub degree into the $m$ free rows.
Writing $u_0=\min_{h\in H}d_X(h)$, we have
\begin{equation}\label{eq:minimum}
 (Z+1)u_0\ge M+5+(\gamma-1)L+\beta,\qquad R_0\ge u_0-3 ,
\end{equation}
by $\mathcal M\ge m+3-u_0$ in \eqref{eq:cover}. In the cases below
$R_0\ge2$. For $q\ge6$ with \eqref{eq:positive}, use $M\ge5q-4$,
$\gamma\ge1$ and $Z\le q-2$. For the direct cases use
$M\ge20q/3-37/6$, $\gamma\ge1$ and $Z\le4q/3$.
In the five-component bases use $M\ge21$, $Z\le5$. The only
possibility there for $\gamma<1$ has $d=-1,t=2,r=0$,
when $Z=2$ and $L\le M-\lambda-1$ suffices.

\subsection{Ordered degree estimates}
There are $I_0=b-q$ internal free positions, one for each gap
within a block. Each other free position needs only one hub and
these hubs are distinct. Suppose a set of $j$ positions fails Hall's
condition. Write
\[
 B'_j=m-j+1,\qquad P(j)=\max\{j,2(j-I_0)\}.
\]
At least $B'_j$ rows fail at every selected position. Each misses
at least $P(j)/2$ hubs, by counting first all positions and then
the end positions. Thus $2\mathcal M\ge P(j)B'_j$.

\begin{lemma}\label{lem:ordered}
If $j\le R_0$ then $j\le I_0$ and
$\rho=R_0-j+1$ satisfies $1\le\rho\le B'_j/2$.
In the order \eqref{eq:zigzag}, let $b'$ be its length, $b$ or $b-1$.
Then
\begin{equation}\label{eq:sort}
 2\mathcal M\ge\min\{(b'+j+1)B'_j/2,\
 jB'_j+2(b'-j+1/2)\rho\}.
\end{equation}
For the opposite-rank pairs we have
\begin{equation}\label{eq:pairs}
 2\mathcal M\ge\min\{(I_0+j)B'_j,\
 2jB'_j+4(I_0-j)\rho\}.
\end{equation}
For $q=5,d=-1,j=1$ the last bound improves to
$\min\{6m,2m+14\rho\}$.
\end{lemma}
\begin{proof}
All failing positions are internal. The two missing degrees on
the free rows at each selected gap sum to at least $B'_j$, and
each is at most $B'_j-\rho$. Consequently both are at least $\rho$.
Use the larger missing degrees into the whole of $X$ in their
original nonincreasing order. For $0<x<B'_j/2$ let $h(x),l(x)$
count the ranks with missing degree at least $B'_j-x$ and $x$,
respectively. The integral of $h+l$ over this interval is at most
$\mathcal M$. Each selected gap meets the first $h$ ranks or lies
wholly among the first $l$.

In \eqref{eq:zigzag} let $u$ and $v$ be the largest smaller and
largest larger ranks on the selected gaps. We have
$u\ge(j+1)/2$, since rank one is incident with only one gap.
The first $l$ ranks span $\max(0,2l-b'-1)$ gaps, giving
$v\ge A_j=(b'+j+1)/2$. Also
$u+v\ge b'+(j+1)/2$ since the $j$ gaps lie in the interval
of ranks $[b'+1-v,v]$ and each smaller rank in
$[b'+1-v,u]$ accounts for at most two gaps.
If $h<u$, some gap avoids the first $h$ ranks. Hence
$j\le 2h+2l-b'-1$ and $h+l\ge A_j$. Otherwise $h+l\ge2u$.
For $x\le\rho$ we have $l\ge v$. Thus
\[
 2\mathcal M\ge 2v\rho+(B'_j-2\rho)\min(A_j,2u).
\]
If $2u\ge A_j$ the conclusion follows. Otherwise this expression
is at least $A_j B'_j$ at $\rho=B'_j/4$ and $B'_j/2$.
On the interval from zero to $B'_j/4$ compare it with the second
term of \eqref{eq:sort} at both endpoints.

For opposite-rank pairs use the $2I_0$ ranks after removing any
singleton. Now $u\ge j$, $v\ge I_0+j$ and $u+v\ge2I_0+j$.
If $h<u$, at most $h$ selected pairs meet the first $h$ ranks
and at most $l-I_0$ lie in the first $l$, so $h+l\ge I_0+j$.
The same integral gives \eqref{eq:pairs}. In the exceptional case
use the original nine ranks. If the smaller rank within the reduced
list is $i\le4$, the larger original rank is at least $10-i$ since
the singleton was in the first five ranks. If $h<i$, then $l\ge10-i$.
Use $l\ge10-i$ also for $x\le\rho$. For $i=1$ this gives
$2m+14\rho$. For $i=2,3,4$ compare with the improved bound at
$\rho=0,m/4,m/2$, using $2i\ge4$ and $10-i\ge6$.
\end{proof}

\subsection{Three tests for a Hall obstruction}
For $j>R_0$, \eqref{eq:cover} with $u_0\le R_0+3\le j+2$
gives the first test
\begin{equation}\label{eq:weak}
 F_j:=P(j)B'_j-2Z(j+2)+2\gamma L+4+2\beta+2\Psi\le0.
\end{equation}
For $r\le0$, combine \eqref{eq:average} and \eqref{eq:energy}
to obtain, for any $j$,
\begin{equation}\label{eq:upper}
 \begin{split}
 U_j:={}&P(j)B'_j-t(m+t+5)+2(d+t)L+8\\
 &+r(b+4t-1-m+2L)-2r^2+4\beta+4\Psi+2\Delta\le0 .
 \end{split}
\end{equation}
Indeed $2E\le Z(m+6-p)+2(D_t-\beta-\alpha L-\Psi-\Delta)$
and $w=m+3-b-t+L$. In either test $P(j)B'_j$ may be replaced by
any valid lower bound on $2\mathcal M$. For $j\le R_0$ replace
$j+2$ by $j+2+\rho$ in \eqref{eq:weak}.

For the third test put
\[
 \mathcal B=\overline e(B)+\sum_{i\in I}(|B|-d_C(i))+
              \sum_{\rm high}(|B|-d_C(y)).
\]
Thus $\mathcal B=W(p/2+w-L)+D_t-\beta-\alpha L-\Psi$.
Choose $m-j$ of the $B'_j$ failing rows. Each contributes at least
$P(j)/2$ missing pairs to $H$, counted separately in $\mathcal B$
even for rows in $Z_0$. Of the rows in $I$ and the high rows at least
$j+3-Z$ are unchosen. Each unchosen high row contributes at least $W$.
The unchosen members of $I$ contribute on average at least $W/2$ if
there are two or more. A single exceptional member of $I$ of degree
greater than $c/2$ causes no loss. If it fails, include it in the
selection. Otherwise, if all other members of $I$ fail, leave one
of them out as the spare failing row. Thus
\[
 2\mathcal B\ge P(j)(m-j)+(j+3-Z)W .
\]
When $B'_j\le p-2$ we can use all $B'_j$ failing rows, gaining
$P(j)-W$ on the right. Substitution gives
\begin{equation}\label{eq:strong}
 \begin{split}
 G_j:={}&(m-j)(P(j)-2t)-(j+2)t+4+(d+t)L+2\beta\\
 &+r\bigl(2(m-j)+L+t-1-r\bigr)+2\Psi\le0 .
 \end{split}
\end{equation}
When available, the gain just described is added to $G_j$.
In particular this bound does not charge $\Delta$ a second time.

\section{Excluding deficient assignments}\label{sec:certificates}
We now exclude every $j$ in \cref{sec:assignment}, reserving
$q=5,\ -1\le d\le4$ for \cref{sec:five}. We give the endpoint
choices explicitly to distinguish estimates valid for every host
from those requiring an integer correction.

\subsection{Reduction to endpoint tests}
Let $C_1(j)$ be the first entry in \eqref{eq:sort} or
\eqref{eq:pairs} and $C_2(j,\rho)$ the second. Write
\[
 \begin{aligned}
 O_1(j)&=C_1(j)-2Z(j+2+B'_j/2)+2\gamma L+4+2\beta,\\
 O_2(j)&=C_2(j,1)-2Z(j+3)+2\gamma L+4+2\beta .
 \end{aligned}
\]
If both are positive for $1\le j\le I_0$, \cref{lem:ordered}
excludes $j\le R_0$. Indeed test the first lower bound at the largest
$\rho=B'_j/2$ and the second at $\rho=1,B'_j/2$. The latter upper
endpoint dominates the first bound. The expressions are concave
in $j$, so only $1,I_0$ are needed. In the following comparisons
we drop $\Psi,\Delta,\beta$ unless a contribution is specified.

Given a real lower bound $M_0\le M$, put
\begin{equation}\label{eq:norm}
 L_0=[M_0-m]_+,\quad m_0=M_0-L_0,\quad
 0\le L_0\le L_{\max}:=M_0-\lambda-1 .
\end{equation}
First reduce $L$ to $L_0$ holding $m$ fixed, then reduce $m$ to
$m_0$. These changes lower the margins in the ranges used below.
The coefficients of $L$ in $O_1,O_2,F_j,G_j,U_j$ are respectively
$2\gamma,2\gamma,2\gamma,d+t+r,2(d+t+r)$.
For the first three the slopes in $m$ are the multiplier of
$B'_j$ in $C_1$ minus $Z$, the corresponding multiplier in $C_2$,
and $P(j)$. All are positive here. The last two slopes are
$P(j)-2Z$ and $P(j)-t-r$, respectively. We use those tests only
where these slopes are nonnegative.

\subsection{Direct cases without a predecessor}
Take $qP_7$ with $q\ge6$, or $b\ge3q$ with $q\ge5$.
Use $P(j)=j$ as a lower bound throughout. For each line below
the three entries on the right are the minima of the constant terms
in the indicated groups after scaling by $432$.
\[
\begin{array}{c|c|c|rrr}
 \text{Range}&M_0&t_{\max}&\text{Ordered}&r\ge0&r\le0\\\hline
 qP_7&20q/3-37/6&q-1&7500&1872&14184\\
 b\ge3q&20q/3+13(b-3q)/9-14/3&q-1&7320&3888&13248\\
 b\ge3q+4&20q/3+13(b-3q)/9-14/3&q&664&12000&14976
\end{array}
\]
The last line covers $t=q$, which \cref{sec:contacts} allows only
for $d\ge q+4$. The lower bounds on $M$ follow from
$M\ge\lfloor 3b/2+2q-7/2+q(q-1)/(2b)\rfloor$, using
$q(q-1)/(2b)\ge(q-1)/6-(b-3q)/18$ for $b\ge3q$.
Use $b'=b$ in the first line, and the weaker $b'=b-1$ in the others.

Here are the comparisons generating the table. Use $L_0=0,L_{\max}$
by affinity, and $2\le t\le t_{\max}$.
\begin{enumerate}
\item For the ordered bounds take $r=-t/3$ since both margins
increase with $r$. Test $j=1,I_0$.
\item For $j>R_0$ and $r\ge0$ take $r=0$. Use $F_j$ at $3,b$
and $G_j$ at $b,\lambda$. The derivative of $G_j$ in $r$ is
$2(m-j)+L+t-1-2r>0$.
\item For $j>R_0$ and $r\le0$ use $F_j$ at $3,I_0$ with $r=-t/3$,
then $U_j$ at $I_0,\lambda$ with $r=-t/3,0$ by concavity.
\end{enumerate}
In each interval the test is concave in $j$ and, after the
substitutions, concave or affine in $t$. Expand the endpoint
expressions in $q-6$ in the first line, and in $q-5,b-3q$ or
$q-5,b-3q-4$ in the other two lines. Every coefficient of positive
degree is nonnegative. Thus no failure is possible.

\subsection{The induction range}
Now $q\ge6$, $-1\le d\le q-1$ and $F$ contains a $P_5$.
Thus $r\ge1$ by \eqref{eq:positive}. In this range $2I_0\le\lambda$.
Use $P(j)$ as defined, and put
\[
 j_*=(2I_0+\lambda)/2 .
\]
For $j>R_0$ apply $F_j$ on $[3,2I_0]$ and $[2I_0,j_*]$,
then $G_j$ on $[j_*,\lambda]$. They are concave on each indicated
interval, and the $m$-slope for $G_j$ is at least $\lambda-2Z>0$.
Retain both tests at $j_*$.

The following are lower bounds $M_0$. In the first line use the
smaller bound only when $M=5q-4$, which requires $6\le q\le8$
and a clique host. In this case $\beta$ is respectively $4,8,13$.
All the bounds follow by taking the floor as above. For the last
line use $b\le3q-1$.
\[
\begin{array}{c|c|rrr}
 d&M_0&\mathrm{I}&\mathrm{II}&\mathrm{III}\\\hline
 -1&5q-4&9&12&297\\
 -1&5q-3&14&26&192\\
 0&5q-3&10&12&405\\
 1&5q+d-2&17&19&350\\
 2&5q+d-2&17&20&1296\\
 3&5q+d-2&16&21&3873/2\\
 4&5q+d-2&14&41/2&1634\\
 5\le d\le q-1&31q/6+3d/2-14/3&121/6&85/3&318725/72
\end{array}
\]
The three columns give minimum constant coefficients using the
following unscaled tests, with a positive denominator cleared
only in column III.
\begin{enumerate}[label=\Roman*.]
\item For $0\le L_0\le L_{\max}$ test $O_1,O_2$ at $1,I_0$,
$F_3$, and $G_{j_*}$. Include $F_{2I_0}$ here for $d=-1,0$.
\item Test $F_{j_*},G_\lambda$ and, for $d\ge1$, $F_{2I_0}$.
Use $0\le L_0\le q-1$ for $d=-1,0$ and $0\le L_0\le q$
otherwise. The first two families have integral $L_0$.
\item Use the same tests as in II for $q\le L_0\le L_{\max}$,
with the common-neighbor correction below. In the first line of the
table retain $2\beta\ge8$ in this column only. For $d=-1,0$ add the
gain $P(j)-W$ at $\lambda$, with the justification below.
\end{enumerate}

\step{Common-neighbor correction}
Any active low row of actual degree greater than $b$ needs at least
$b+1-\mu=(b-t+r+2)/2$ exterior neighbors. By \eqref{eq:weighted}
at least
\[
 \frac{q+d+3-\ell}{q+d+3+\ell}L
\]
low rows satisfy the projection estimate. We may count all inactive
rows, regardless of degree, since they contribute zero contacts and
create no common neighbors in $B$. Reduce $L$ to $L_0$ and call
the result $a_0$. By \eqref{eq:tangent}, $2\Psi\ge\mathcal P(J,a_0)$,
where $J=b+t-r$. Replacing $J$ by $J_1=b+t-1$ can increase this
lower bound by at most $(r-1)L_0$. This is paid by the reduction
from $r$ to $1$, since the derivatives in $r$ of $F_j,G_j$ after
dropping $\Psi$ are respectively $2(j+2)+L$ and
$2(m-j)+L+t-1-2r$. Thus all comparisons use $r=1$.

\step{The extra failing row}
For $d=-1,0$ and $L_0\ge q$, the normalized count gives
$m_0-j+1\le b+1-3$ for $j\ge j_*$. If the actual count exceeds
$p-2$, then $m-m_0\ge2$ and the increase in $G_j$ is at least
$2(P(j)-2Z)\ge P(j)-W$. Otherwise use the additional row in
\eqref{eq:strong}. The gain is therefore allowed throughout this
interval after normalization. It suffices to use it at the upper
endpoint, since it is nonnegative at $j_*$.

\step{Checking the coefficients}
For I and II use the endpoints in $L_0$ and $\ell=1,q-2$ by
affinity in each variable. For III add
$\mathcal P(J_1,a_0)$ and use the two endpoints in $L_0$ by
concavity. Multiply by $(q+d+3+\ell)^2$ to get degree at most three
in $\ell$ and use \eqref{eq:bernstein} on $[1,q-2]$. In the first
seven lines expand in $q-6$. In the last set $q=6+x+y$, $d=5+y$.
All nonconstant coefficients are nonnegative. This proves strict
positivity of the margins and completes the induction step.

\section{The five-component boundary}\label{sec:five}
It remains to check $q=5$, $-1\le d\le4$. This case uses no
predecessor. We include the endpoint details since rounding the host
order too early loses a unit in some of the tests.

\subsection{Host orders and low rows}
Use subscripts $-$ for the clique interval and $+$ for the strictly
linear interval. Write $M=M_\pm+v$, where $v=0$ on the first
interval and $v\ge0$ on the second. On substituting the floor of
\eqref{eq:star} and the next integer we obtain
\[
\begin{array}{c|rrrrrr}
d&-1&0&1&2&3&4\\\hline
M_-&21&22&23&25&26&28\\
\beta_-&1&5&10&4&10&3\\
M_+&22&23&24&26&27&29\\
\beta_+&0&0&0&0&0&0
\end{array}
\]
Here $2\le t\le4$, and $w=M+3-b-t$. By \eqref{eq:rrange} the
only negative $r$ possible is $-1$. At $t=3$ it gives
$A_t(-1)\le-27/8-v$. At $t=4$ the two rows of values of
$A_4(-1)+v$ are
\[
 (3,-1/2,-5,1/2,-5,3/2),\qquad
 (3,7/2,4,7/2,4,7/2).
\]
Every exterior row is then active, since an inactive row costs
$\mu\ge7$. Thus the exterior is a matching.

Here is a useful estimate for $t=4$, also when $r=0$.
Each edge joining a high row to an active low row costs at least
one in $\Delta+\Pi$. Indeed either the high row misses a contact
relative to $p$, or its neighbor has at most $W$ contacts by
\cref{lem:space}. These edges are isolated components since $\ell=1$.
An edge between two active low rows costs one in $L-e$. All edges
meeting an inactive row can be paid for by the number of inactive
rows, by the star and forest bounds. Such rows each pay $\mu$ in
$\Pi$. Therefore
\begin{equation}\label{eq:halfsave}
 \Psi+\Delta\ge L/2,\qquad 4\Psi+2\Delta\ge2L .
\end{equation}
The second inequality follows by the same count, with a unit of
$\Delta$ paying for just one low neighbor. When $\mu$ is a
half-integer but not an integer, $\Pi\ge L/2$. When $d=-1,t=4,r=0$
we also have $\Psi+\Delta\ge L$, as a low--low edge pays a further
unit in $\Pi$.

For $t=4,r=-1$ it follows that $L\le A_4(-1)/(\alpha+1/2)$.
When $d=-1$ this gives $L\le6$, and in fact $L\le5$.
Equality at six requires $\mathcal D=9$ with $p=8,W=6,g=3$.
In the doubled identity in \cref{lem:caps}, since $p-2>g$, equality
in the strongest bound forces $\widehat E_I=\sum M_i=0$, and every
missing pair of $B$ lies within $T_0$. Thus every $e_i=0$ by
pairwise nonnegative sums, and $\sum_{z\in T_0}u_z=6$.
Each $z$ missing a member of $I$ has $u_z\ge2$. At least three
members of $T_0$ must see all eight members of $I$, contrary to
$\widehat d_I(z)\le2+\widehat{\overline d}_B(z)\le7$.
In this case every high row has eight contacts, so $\Delta=0$
and $2\Psi\ge L$.

These bounds give $L<s$ for $r=-1$. By \cref{sec:retain} only
$d=-1,0$ need this check when $r\ge0$. Suppose $L\ge s$.
The quantity $Q=A_t(r)-\alpha s$ decreases with $v$. For $t=2,3$
and $d=-1$ its respective upper bounds are $4,29/8$, whereas
$\min\{\mu,\ell(s-\ell-2)/2\}$ is at least $9/2,4$, respectively.
For $d=0$ and $t=2,3,4$ the corresponding upper bounds are
$1/2,-1/8,2$, all below the same minimum. These comparisons use
$r=0,\lfloor t/2\rfloor$ by convexity. Finally, at $d=-1,t=4$
the three upper bounds for $r=0,1,2$ are $3,4,6$.
At $r=1$ use $\mathcal D\ge(p-4)W/2-\binom W2=5$ in place
of three, saving two. At $r=0,2$ we have $\Pi\ge L/2$.
If all rows are active this gives $\Psi\ge s/2+(s-3)/2>6$.
Otherwise $\Psi\ge\mu+(L-1)/2>6$. This proves $L<s$ in all cases.

\subsection{The tests for negative \texorpdfstring{$r$}{r}}
Here $t=4,r=-1,Z=5$. Keep $L$ fixed and take $v=0$ for the
lower margins. In \eqref{eq:upper} the slope in $v$ for a lower
bound $aB'_j$ on $2\mathcal M$ is $a-3$. In the applications
below $a\ge4$. In \eqref{eq:weak} the ordered second entry at
$\rho=B'_j/2$ has slope at least $2I_0-Z$ for opposite pairs and
$b+1/2-Z$ otherwise. All other slopes used are positive.

For $j\le R_0$, use $U_j$ with $C_1$ and retain $2L$ from
\eqref{eq:halfsave}. For $C_2$ use $F_j$ with $j+2+\rho$ at
$\rho=1,B'_j/2$, except that at $j=I_0$ in the paired case
$C_2=C_1$ and we use $U_j$ again. Test the endpoints in $j$
of each resulting interval, separating $j=1$ for $d=-1$ and
using the improved bound of \cref{lem:ordered} there.
For $j>R_0$ use $F_j$ on $[3,2I_0-1]$, retaining $2\Psi\ge L$
for $d=-1$. Use $U_j$ with the $2L$ saving on $[2I_0,\lambda]$.
For $d=-1,L\le1$ move $j=8$ to the first test and start the second
at nine. The tests are concave or affine in $j$ on these intervals
and affine in $L$. The resulting bounds are listed below.
Each pair denotes clique and strictly linear values, respectively.
A dash indicates that $A_4(-1)<0$.
\[
\begin{array}{c|c|c|c|c|c}
d& L\text{ upper bound}& C_1& C_2&F_j&U_j\\\hline
-1&5,5&7,6&8,9&1,6&1,2\\
0 &-,3&-,14&-,26&-,11&-,16\\
1 &-,2&-,28&-,9&-,14&-,28\\
2 &0,1&59,47&20,13&31,26&52,47\\
3 &-,1&-,127/2&-,16&-,20&-,53\\
4 &0,1&93,86&25,20&24,25&67,70
\end{array}
\]

\subsection{The tests for nonnegative \texorpdfstring{$r$}{r}}
Normalize by \eqref{eq:norm} with $M_0=M_\pm$, retaining $2\beta$.
For $O_1,O_2$ test $j=1,I_0$, $r=0$, $t=2,4$, using the ordinary
opposite-rank bound at $d=-1$. In these tests and those below,
use the endpoints of the stated $L_0$ interval by affinity.

For $j>R_0$, the following are the $j$ endpoints for the two tests.
\[
\begin{array}{c|l|l}
 & F_j&G_j\\\hline
d=-1,0 &3,\ 2I_0,\ 2I_0+1&2I_0+2,\ \lambda\\
d\ge1&3,\ 12&13,\ \max(13,2I_0),\ \lambda
\end{array}
\]
They split each test at every change of slope of $P(j)$. Start from
$t=4,r=0$ and add the following lower bounds to the margins, where
$m_0=M_0-L_0$.
\[
\begin{array}{c|l|l|c}
 & F_j&G_j&W\text{ upper bound}\\\hline
t=4,\ r=0 &0&L_0\ \text{if }d=-1,1,\ \text{else }0&4\\
t\le3,\ r=0 &2(j+2)-L_0 &2m_0-j+2-L_0&3\\
r\ge1 &2(j+2)+L_0&2(m_0-j)+L_0+2&2
\end{array}
\]
In the second line the increments are the exact differences at
$t=3$. In the third line take $r=1,t=4$. These choices work
since $L_0\le10$, $2(j+2)-L_0\ge0$ and
$2m_0-j+2-L_0-r>0$ in the indicated ranges.

In the first line \eqref{eq:halfsave} gives the further bound
\[
 L_0\le\min\left\{L_{\max},
 \left\lfloor A_4(0)/(\alpha+1/2)\right\rfloor\right\},
\]
using $\alpha+1$ when $d=-1$. For $G_j$ add $P(j)-W$
when $L_0\ge5$ on the clique interval, and when $L_0\ge6$
on the strictly linear interval, with threshold five also at
$d=0$. Indeed $L_0>0$ gives $m=m_0$, and $B'_j\le p-2$
throughout these intervals. Using the preceding upper bounds on $W$
and splitting the integer interval of $L_0$ at the threshold gives
the following minima over both host ranges.
\[
\begin{array}{c|r|rr|rr|rr}
 &\text{Ordered}&\multicolumn{2}{c|}{t=4,r=0}
 &\multicolumn{2}{c|}{t\le3,r=0}&\multicolumn{2}{c}{r\ge1}\\
 d&& F&G& F&G& F&G\\\hline
 -1&2&6&2&14&2&28&4\\
 0&26&8&6&10&7&26&10\\
 1&17&6&6&12&12&28&14\\
 2&21&36&9&37&22&46&25\\
 3&24&39&13&49&28&49&30\\
 4&28&45&22&55&40&55&40
\end{array}
\]
All margins are positive. Hall's theorem now fills the remaining
positions with distinct rows. All edges used are original representatives,
apart from the host triple in the matching case, whose colors were
excluded from the remaining cut. This completes the five-component
base, and with \cref{sec:certificates} proves \cref{prop:long}.
\hfill$\square$

\section{Removing a three-vertex component}\label{sec:delete}

\begin{proposition}\label{prop:triple}
Let $q\ge3$ and suppose that $F$ has a three-vertex component and
at least one longer path. Put $F'=F-P_3$. If $n=N$, then
$S(n)$ colors force $F$. For $n>N$, it suffices that $S_{F'}(u)$
colors force $F'$ at $u=n-1$ and $u=n-4$.
\end{proposition}

\subsection{The two palette comparisons}
Continue with the representative of \cref{sec:cycles}. For the spanning
host, Erd\H os--Gallai gives $c\ge k-1$, since
$2S(N)/(N-1)\ge k-2+6/(k+1)$. The case $\ell=0$ has been excluded
in \cref{lem:wedge}. If $\ell=1$ then $w=3$ and $c\ge8$. For $p\le1$
we have $T+e\le6<c+2$. For $p\ge2$ the bound
$3p+3-L_p<c+2$ follows by convexity at $2$ and $c/2$.
This contradicts \eqref{eq:surplus}.

Assume $s=n-N\ge1$. The parameters of $F'$ are $q-1,b-1,N-3,k-3$,
and the two host orders have excesses $s+2$ and $s-1$ over $N-3$.
For $j=1,4$ direct subtraction gives
\begin{equation}\label{eq:del}
 S(n)-S_{F'}(n-j)
 =\min\{3k-6+\xi,\ n-1+(j-1)(b-1)+\beta\}.
\end{equation}
The first term is at least $n-1$ because $n_*\le3k-5$ and
$\xi=b[n-n_*]_+$. If $x$ had degree at least $N$ in $R$, delete $x$
and merge all colors occurring at $x$ to one color on the remaining host.
This loses at most $n-1$ colors in total. A rainbow $F'$ in the merged
coloring uses at most one original star color. At most $N-3$ neighbors
of $x$ are occupied, so two of the at least three unused representative
spokes avoid that color. This gives $F$. Hence
\begin{equation}\label{eq:max}
 \Delta(R)\le N-1 .
\end{equation}

Put $a=\lfloor(2q-3)/3\rfloor$ except that $a=2$ when $q=4$.
Call a vertex \emph{low} if its degree in $R$ is at most $b+a$.
Suppose a center $x$ has three low neighbors $u,v,z$. Deleting these
four vertices removes at most
\[
 (N-1)+3(b+a)-3=N+3b-4+3a
\]
representative edges, since each of the three spokes is counted twice.
On the remaining host merge the three spoke colors into one color.
No surviving representative uses any of them, so the surviving
representative count still bounds the palette from below. If the count
reaches $S_{F'}(n-4)$, a rainbow $F'$ uses at most one of the three
spoke colors, and the other two spokes restore the deleted triple.

For $q\ne4$ the charge fits in \eqref{eq:del} because
$3a\le b+2q-4$ and
\[
 s+\beta\ge n_*-N=\frac b2+q-\frac52+\frac{q(q-1)}{2b}
 \ge2q-3\ge3a.
\]
The penultimate inequality follows from $(b-q)(b-q+1)\ge0$.
For $q=4$ we need $s+\beta\ge6$. If $b\ge5$ the real lower bound
exceeds five and $s+\beta$ is integral. At $b=4$ the only shortfall
is $n=19$, by exactly one. At this host a center with three low
neighbors must have degree thirteen and all three neighbors must have
degree six, by equality in the deletion charge. This applies to any
chosen three of its low neighbors.

Thus every vertex has at most two low neighbors, with the one
exception just described. We now finish according to the number
$\ell$ of cycle vertices missing from $k$.

\subsection{One or two missing cycle vertices}
\step{One missing vertex}
If $\ell=1$ then $c=N-3$ and $e\le1$. Indeed two incident edges of
$R[Y]$ give a triple. With two disjoint edges, join an endpoint
of one to an endpoint of the other in the host. Choose the incident
representative edge whose color differs from that of the join.
The resulting rainbow triple has at most one color represented
on the cycle. Open $C$ at the forbidden edge if necessary, obtaining
all of $F'$.

There is at most one nonlow exterior row. For $q\ne4$ this follows
from $a\ge\lfloor(q-1)/2\rfloor$, since every nonlow row must meet
the exterior edge and see at least $b+a$ cycle vertices. Two such
ends violate \cref{lem:space}. For $q=4$ every row has degree
at most $\lfloor c/2\rfloor+1=b+2$, and is low.

The exceptional deletion budget at $q=b=4,n=19$ is addressed
directly here. A nonlow row is impossible, but a cycle vertex
receiving at least three spokes must receive them only from rows
of degree six. Such a row needs the exterior edge, of which there is
at most one, so there cannot be three of them.

A cycle position receiving two or more spokes forces each neighboring
position to receive none. Otherwise center a triple on the first
position and use the adjacent spoke to extend the remaining cycle
path to order $c$. The third exterior vertex is distinct by
nonconsecutiveness. Hence $T\le c$ if every row is low, by summing
over adjacent positions. With one nonlow row the same argument
gives $T\le3c/2$, and $p\ge2$ gives $D\ge c-3$.
Both bounds contradict \eqref{eq:surplus}.

\step{Two missing vertices}
Here $q\ge4$, $c=2b+q-2$ and $w_*\le c-1$. If at most three rows
are active, then $T\le3p$ and $e\le3(w-1)/2$ by \cref{lem:space}.
For $p\ge2$, use $3p\le3c/2$ and $D\ge c-3$ to obtain at most
$2c$ on the left of \eqref{eq:surplus} at $w_*$. For $p\le1$
the bound is smaller than $2c+3$ as well.

If at least four rows are active, then $R[Y]$ is a matching.
An exterior triple would leave an active row whose spoke gives
a path of order $c+1=N-3$ with $C$. All exterior rows are low
since $\lfloor c/2\rfloor+1\le b+a$. Except at the shortfall in
\eqref{eq:del} we have $T\le2c$. For $p\ge2$ use $e\le w/2$
and $D\ge c-3$. For $p\le1$ use $T\le w$. Both give strict
contradictions at $w_*$.

At the shortfall $q=b=4,n=19$ we have $c=10,w=9$. Suppose
a cycle vertex receives at least three spokes. Every row sending
one has degree six, and therefore has five alternating contacts
and a matching mate. Fix the alternating side $A$ of the first
such row. All the others see exactly $A$, since by \cref{lem:loss}
a row meeting the opposite side has at most one contact.
Every vertex of $A$ therefore receives at least three spokes,
so every row meeting $A$ has degree six and sees all of $A$.
Each mate has no cycle contacts by \cref{lem:space}. There are
at most four such matched rows. The other rows, apart from their
mates, have at most one contact each. Thus $T\le21$, $e\le4$ and
$D\ge L_5=10$, too few for \eqref{eq:surplus}. If no cycle
vertex receives three spokes, the preceding argument already applies.

\subsection{A longer exterior path}
Suppose $\ell\ge3$, so $q\ge5$. Let $H$ consist of the nonlow
vertices of $Y$. We first prove that $R[H]$ is independent.
Otherwise take a longest path in $R[H]$ of order $z\ge2$.
Every neighbor in $H$ of an endpoint is on the path. If an endpoint
has $d'\ge2$ such neighbors, the farthest closes a cycle of order
at least $d'+1$, so $d'\le\ell$ by \cref{lem:space}.
This also holds if $d'=1$. Adding at most two low neighbors bounds
the endpoint's degree in $Y$ by $\ell+2$. Since $\ell\le q-2$,
both endpoints are active. Consequently $z\le\ell+1$.
Now the sharper bound $(z-1)+2$ on the degree in $Y$ shows that
each end has at least $b+a-z\ge r:=b+2-z$ cycle contacts.

Choose $r$ contacts from each end. If the sets agree, all cyclic
gaps have length at least $z+1$. Otherwise let $i$ be the size of
their intersection. At most $2(r-i-1)$ gaps can join positions
exclusive to the same set, since each difference is nonempty.
Of the $2r-i$ gaps at least $i+2$ are therefore of length at least
$z+1$, and the others have length at least two. For $z=2$ this
gives $c\ge3r=3b$, which is impossible. For $z\ge3$ it gives
\[
 c\ge \min\{r(z+1),\,4r+2(z-1)\}.
\]
Both terms exceed $2b+q-\ell$. The second is minimized at
$z=\ell+1$ and exceeds $c$ by $2b-q-\ell+4$. The first is concave
in $z$, and its differences at $3,\ell+1$ are
$2b-q+\ell-4$ and $\ell(b-\ell)+2-q$, respectively. The latter
is at least $(\ell-1)(q-\ell-1)+1$. This proves independence.

Each member of $H$ now has at most two exterior neighbors and at least
$b+a-1$ spokes. Thus $H\ne\varnothing$ requires
$\ell\le q+2-2a\le3$. At $\ell=3$ equality forces each such row
to have two exterior neighbors and $c/2$ cycle contacts.
Two such rows cannot share an exterior neighbor by \cref{lem:space}.
If their two stars are disjoint, use one as the prescribed triple.
The other extends $C$ by two vertices to give $F'$. Hence $|H|\le1$.

Every low row sees at most two low rows, and so does each vertex
of the cycle. At $\ell=3$, this gives $e\le w+1$ and
$T\le2c+p$ if $H\ne\varnothing$, or $T\le2c$ otherwise.
In the former case $D\ge L_p\ge p$. As $w_*\le c$, the resulting
bound is less than $3c+5$. For $\ell\ge4$, $H$ is empty,
$e\le w$, $T\le2c$ and $w_*<2c$. This too contradicts
\eqref{eq:surplus}. Together with \cref{lem:wedge} this proves
\cref{prop:triple}.\hfill$\square$

\subsection{Closing the induction}
\begin{proof}[Proof of \cref{thm:main}]
The all-triple case is \cite[Proposition~3.1]{Short}. Otherwise
$\sum_i(a_i-1)=h-q>0$. Deleting an actual $P_3$ preserves this
positive integer and the list of longer components. We induct on
the number of triples, with the claim on all admissible hosts at
each stage. When no triple remains and at least two paths remain,
apply \cref{prop:small} up to four paths and \cref{prop:long}
for five or more. If exactly one longer component
is present, stop at two paths, one of them a triple. In that case
\cref{lem:range} gives $\ell=0$, which \cref{lem:wedge} excludes.
Thus no assertion for one path is needed. At every remaining stage
\cref{prop:triple} gives the upper bound, including at the spanning
host. The two extremal colorings give equality.
\end{proof}

\clearpage
\phantomsection

\end{document}